\documentclass[11pt]{article}
\usepackage[a4paper,width=157mm,top=27mm,bottom=28mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black,
  pdftitle={Covering, Separation, and Membership at All Positive Integer Levels Over a Group Basis},
  pdfauthor={Qian Peng and Peiwei Wu}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\G}{\mathcal G}
\newcommand{\sol}{\mathcal G_{\mathrm{sol}}}
\newcommand{\N}{\mathsf N}
\newcommand{\Pol}{\operatorname{Pol}}
\newcommand{\Bool}{\operatorname{Bool}}
\newcommand{\co}{\operatorname{co}}
\newcommand{\eps}{\varepsilon}
\newcommand{\LL}{\mathcal L}
\newcommand{\HH}{\mathbf H}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\down}{\mathord{\downarrow}}
\newcommand{\up}{\mathord{\uparrow}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\Fcal}{\mathcal F}
\newcommand{\Ucal}{\mathcal U}
\newcommand{\Dcal}{\mathcal D}
\title{Covering, Separation, and Membership at All Positive Integer Levels Over a Group Basis}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 29, 2026}

\makeatletter
\let\fulltitle\@title
\def\titlelines#1 at #2\relax{#1\\at #2}
\def\@title{\expandafter\titlelines\fulltitle\relax}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
For every input integer $n\ge1$ we decide finite-list covering at the
$n$th Boolean polynomial closure of a quotient-closed Boolean algebra
$\G$ of group languages, given a neutral-element test for $\G$.
On any DFA over the input alphabet the test asks whether every finite
group morphism with fibers in $\G$ maps some accepted word to the
identity. Separation and membership follow at the same level.
Regular traces certify group values at which an entire forest of
comparisons can share one root. This removes the need for a prescribed
bound on group orders or on the lengths of comparison chains.
The test is effective for all finite groups, finite abelian groups
and finite $p$-groups, uniformly in the prime.
The argument also permits adjoining the fibers of an arbitrary
supplied finite monoid morphism to the basis. For all finite solvable
groups, uniform covering is equivalent to extending partial injections
to permutations generating a finite solvable group. Even membership
at level one on a binary alphabet suffices for this equivalence.
The unrestricted solvable case remains open here.
\end{abstract}

\section{The decision problem}\label{sec:problem}

Fix a finite alphabet $A$. A cover of $K$ avoiding $L_1,\ldots,L_d$
is a finite family whose union contains $K$ and whose members each
miss at least one $L_i$. In a union-closed class one obstacle gives
separation, and taking $A^*\setminus K$ as that obstacle gives membership.

For a language class $C$, let $\Pol(C)$ consist of all finite unions of
marked products of the form $U_0a_1U_1\cdots a_sU_s$ with $a_i\in A$ and $U_i\in C$.
We allow $s=0$ and the empty union. Write $\Bool$ for Boolean closure.
Starting with a Boolean algebra $\G$ of group languages closed under
left and right word quotients, put
\[
 B_0=\G,\qquad P_i=\Pol(B_{i-1}),\qquad B_i=\Bool(P_i)\quad(i\ge1).
\]
We call a morphism from $A^*$ to a finite group a \emph{coordinate}
if all its fibers belong to $\G$. Coordinates are closed under finite
products. Every language of $\G$ is recognized by a coordinate. Indeed,
its syntactic monoid is a quotient of a finite group and the syntactic
classes are Boolean combinations of two-sided quotients of the language.
We impose no closure condition under changes of alphabet.

\begin{mainthm}[Uniform covering at positive integer levels]\label{thm:main}
There is a single algorithm which, given $A$, a positive integer $n$,
automata for $K,L_1,\ldots,L_d$ and a total decision procedure on
arbitrary regular inputs $V\subseteq A^*$ for
\[
 \N(V)\quad\Longleftrightarrow\quad
 1\in\eta(V)\ \text{for every coordinate }\eta,
\]
decides whether $K$ has a cover in $B_n(\G)$ avoiding $L_1,\ldots,L_d$.
Separation and membership follow at the same level. No bound on group order,
grade or test size is required.
\end{mainthm}

The predicate says precisely that $\{\eps\}$ cannot be separated from
$V$ by a language of $\G$. An identity fiber missing $V$ separates,
and any separator contains the identity fiber of its syntactic morphism.
Thus full separation at the basis suffices. The algorithm calls $\N$
on auxiliary regular languages that need not be unions of fibers of the
input recognizer. A list of kernel labels for that recognizer alone
does not provide these answers. For instance, the unary parity
recognizer has the same kernel labels for the trivial basis and for
length modulo three. Both parity classes contain multiples of three.
The two predicates nevertheless disagree on $\{a\}$.

The order of the quantifiers is
$\forall\eta\,\exists w\in V\;(\eta(w)=1)$.
An auxiliary automaton can be determinized over $A$ before each call.
The algorithm needs no test over a larger alphabet. It uses no
advice depending on $n$ and gives no elementary running-time bound.
Section~\ref{sub:finitefactor} proves that the neutral test is necessary
for uniform access to all positive half levels over a pure group basis.
Even a program for all positive integer levels on the same alphabet
need not supply the test uniformly.

\paragraph{Recovering all coordinates.}
Enumerate finite group tables and assignments of the letters. Keep a
candidate $\theta$ if and only if
$\N(A^*\setminus\theta^{-1}(1))$ is false. Necessity follows by using
$\theta$ itself. For sufficiency, some coordinate $\eta$ has
$\eta^{-1}(1)\subseteq\theta^{-1}(1)$. If $\eta(x)=\eta(y)$, choose
$z$ with $\eta(z)=\eta(x)^{-1}$, possible since the finite image is a
group. Then $\theta(xz)=\theta(yz)=1$, so $\theta(x)=\theta(y)$.
Thus every fiber of $\theta$ is a union of $\eta$-fibers. This also
explains why a generating family closed under products suffices for the
predicate. One may repeat the trivial map to obtain an infinite enumeration.

\paragraph{Context.}
The trivial basis $\{\varnothing,A^*\}$ gives the Straubing--Th\'erien
hierarchy \cite{Pin,Str,The}. The group hierarchy permits every finite
group, while the modular basis permits only tests on length modulo an
integer. Marked products and their closure properties have a long
history \cite{PW97}. Place and Zeitoun \cite[Theorem~8]{PZ19} proved
covering and separation at levels $1/2,1,3/2$ for group bases with
decidable separation. Their computation of the optimal
$\eps$-approximation \cite[Lemma~24]{PZ19} already uses failed
separations of $\{\eps\}$ from rating fibers, precisely the neutral
tests above on those fibers.
Their later reduction \cite{PZ24}, stated in \cite[Corollary~12.3]{PZ26},
gives membership at level $i+1$ from covering at level $i\ge1$.
For a group basis with decidable separation this yields level-two
membership \cite[Corollary~12.5]{PZ26}. Iteration would require
level-two covering. Theorem~\ref{thm:main} supplies covering at level
two and at every higher integer level, using only the indicated
instances of basis separation.

There is a separate reduction for modular predicates in the presence
of successor. Place, Ramanathan and Weil
\cite[Corollary~5.2 and Section~5.3]{PRW} reduce covering for
$\mathcal B\Sigma_n(<,{+}1,\mathrm{MOD})$ to covering for
$\mathcal B\Sigma_n(<)$ for $n\ge1$. Together with \cite{PengWu}
this already handles that logical fragment. It uses the special
form of length congruences and the local predicates.

The manuscript \cite{Li} in Wentao Li's research archive decides
finite-list covering at positive half levels and simultaneous
comparisons on a given finite tree. Its group-basis argument allows a finite quotient in addition to a group
basis with decidable separation. We use the ideas of regular
traces, repeated cuts and two approximation precisions from that work.
A related note \cite{LiNote} studies an obstruction involving incomparable
idempotents at the Boolean step. The construction in
\cite[Theorem~A]{LiBool} gives a positive variety with
decidable separation for which membership in both the second difference
class and the Boolean closure is computably enumerable complete, even
on two letters. Thus one cannot infer Boolean membership from positive
separation in general. Here one finite certificate must handle
comparison paths of every length. A decision procedure for any
one finite tree gives no criterion for stopping this search.

\paragraph{Comparison with the two classical hierarchies.}
Our companion paper \cite{PengWu} decides covering for every $n\ge0$
over the trivial basis and over the dot-depth basis
$\{\varnothing,\{\eps\},A^+,A^*\}$. Theorem~\ref{thm:main} recovers its
positive Straubing--Th\'erien levels. For $A\ne\varnothing$ the
dot-depth basis lies outside the group hypothesis, since some positive
power of each letter has the same image as $\eps$ in any finite group.
Independently and contemporaneously, Wu and Zhao \cite[Section~2]{WZ}
decide simultaneous agreement for an arbitrary finite list of states
of a deterministic automaton, uniformly in the integer dot-depth
level. They explicitly derive finite-list covering by testing tuples
of final states of a product automaton. Both results therefore cover
the dot-depth problem in its full finite-list form.

\paragraph{Reduction for one finite coordinate.}
In fact the Straubing--Th\'erien result of \cite{PengWu} already gives
the entire explicitly finite group-basis case. Take the joint
coordinate $\theta:A^*\twoheadrightarrow H$ of the given finite
algebra, so that $\G_\theta$ consists of all unions of its fibers.
For $h\in H$ a finite transducer $\tau_h$ starts at $h$ and, on
reading $a$ in state $x$, outputs $(x,a)$ and moves to $x\theta(a)$.
Write $\mathrm{ST}_n$ for level $n$ over the trivial basis on $H\times A$.
For every $n\ge0$ we have
\[
 L\in B_n(\G_\theta)\quad\Longleftrightarrow\quad
 L=\bigcup_{g\in H}\bigl(\theta^{-1}(g)\cap\tau_1^{-1}(T_g)\bigr)
 \quad\text{for some }T_g\in\mathrm{ST}_n .
\]
At zero choose each $T_g$ full or empty. Changing the starting state
from $1$ to $h$ permutes the output letters by left multiplication.
Every $\mathrm{ST}_n$ is invariant under letter permutations by
induction on its definition.

For the induction step fix the final value $g$ of a marked product.
Guess the values just before its markers and mark the corresponding
decorated letters. Each gap now runs between prescribed states $x,y$,
so its image is $x^{-1}y$. The induction hypothesis on this fiber,
with the initial state shifted to $x$, gives the lower-level
Straubing--Th\'erien test for the gap. Take the finite union over the
guesses. Conversely, in a decorated marked product the markers specify
the pre-marker states. Pull back each gap test starting at its prescribed
$x$, intersecting with the basis condition $\theta^{-1}(x^{-1}y)$.
The induction hypothesis puts this intersection in the preceding level.
With no markers there is just the gap from $1$ to $g$. Taking Boolean
combinations separately on each final fiber proves the equivalence.

For covering, replace each input language $X$ by the regular image
$\tau_1(X\cap\theta^{-1}(g))$ and solve one Straubing--Th\'erien
instance per $g$. A cover gives a cover on each image by the displayed
formula. In reverse, pull each piece back and restrict it to its final
fiber. It still misses the corresponding obstacle. Invalid decorations
never occur in the input images.

Every finite cover over an arbitrary $\G$ uses just one joint finite
coordinate, obtained by multiplying the coordinates of all its basis
tests. Enumerating such coordinates therefore finds a cover whenever
one exists. It gives no stopping rule when none exists. The issue is
to decide that case without bounding the group orders in advance.
Section~\ref{sub:finitefactor} shows how to retain an arbitrary
supplied finite monoid coordinate alongside the group tests.
Taking the finite coordinate to record emptiness gives the usual
extension of a group basis by $\{\eps\}$, including dot-depth when
the group basis is trivial.

For the basis $\sol$ of all finite solvable groups, with derived length
unbounded, we obtain a converse. Throughout the paper, an inverse
automaton has one partial injection per positive letter. Its edges
for the corresponding reverse letter are exactly those of the inverse
partial injection. We use the same convention for inverse graphs.

\begin{mainthm}[Solvable groups]\label{thm:sol}
The following problems are equivalent under effective reductions
uniform in the finite input alphabet and the finite free rank. The
reductions may enlarge the alphabet or change the rank.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item Decide covering at $B_n(\sol)$ uniformly in the positive integer $n$.
\item Decide membership at $B_n(\sol)$ uniformly in the positive integer $n$.
\item Decide membership at $B_1(\sol)$, even when restricted to loop
languages of finite connected inverse automata with one vertex serving
as both initial and sole final state.
\item Given finitely many partial injections on a finite set, decide
whether they extend on a common finite superset to permutations generating
a solvable group.
\item Compute finite generators of the prosolvable closure of a finitely
generated subgroup of a finite-rank free group.
\item Decide whether such a subgroup is prosolvably dense in the free group.
\item Decide $\N(V)$ for $\sol$ on regular inputs.
\end{enumerate}
\end{mainthm}

Here an arrow means that a procedure for its source supplies one
for its target. The eight reductions are
\[
 (1)\longrightarrow(2)\longrightarrow(3)\longrightarrow(4)
 \longrightarrow(5)\longrightarrow(7)\longrightarrow(1),
 \qquad (5)\longleftrightarrow(6).
\]
The last step of the cycle applies Theorem~\ref{thm:main}. In
Section~\ref{sub:binary} we show that membership at level one over
two letters already suffices. These equivalences leave open the
existence of a decision procedure for unrestricted finite solvable groups.

\begin{example}\label{ex:neutral}
Let $V$ consist of words of odd length over $\{a\}$. For the basis of
all finite $3$-groups, $\N(V)$ holds. In each coordinate the order of
the image of $a$ is odd, so a word of that length maps to $1$. Yet no
one word in $V$ works in every coordinate, as cyclic groups of
arbitrarily large $3$-power order show. The length test modulo two
immediately refutes $\N(V)$ for the modular basis.
\end{example}

\paragraph{What the group basis changes.}
We develop the comparison trees, grades and descent of
\cite[Sections~1--3]{PengWu} and give the needed enlargement, grid
and transport arguments of \cite[Sections~4--8]{PengWu} here.
The construction retaining a predecessor also has its origin in
\cite[Sections~9.1--9.2]{PengWu}. In place of the ordering of
derivations in \cite[Section~9.3]{PengWu}, we must now keep track
of the possible group values of a whole row.

Consider two requirements on descendants of one root. Separate witnesses
might realize the first at one group value and the second at another.
Even equality of the two values would leave open whether a single root
can serve both. We attach a regular trace language to a row of a table.
The row permits any finite forest of its listed branches. For each group
value in the closure of the trace image we prove that the whole forest
can be served at one root of that value. The only cyclic uses of other
rows require the identity value. In particular a marked letter needs
two neutral flanks, and an insertion must join its center to all
outstanding requests at once. Sections~\ref{sec:sound} and~\ref{sec:complete}
justify these requirements directly. The proof of Theorem~\ref{thm:main}
does not assume the decision theorems of \cite{PengWu,Li}.

Sections~\ref{sec:comparison}--\ref{sec:sound} describe the searches
and prove soundness. Sections~\ref{sec:enlarge}--\ref{sec:complete}
prove existence of a finite table, with bounds that need never be
computed. Section~\ref{sec:groups} supplies procedures for $\N$ and
Section~\ref{sec:sol} proves Theorem~\ref{thm:sol}. As a comparison,
for nilpotent groups with prime divisors in a nonempty set $S$,
Section~\ref{sub:nil} shows that uniform covering is equivalent to
testing membership in $S$, already detected by unary languages.
Section~\ref{sec:weak} shows that decidable membership in a fixed basis
can coexist with undecidable first-level membership.
Section~\ref{sec:tests} describes the finite checks.

\section{Comparisons and pointlike sets}\label{sec:comparison}

Determinize the input automata and take the image morphism
$\mu:A^*\to M$ of their joint transition action, including the
set of letters read as an extra component. All input languages are
unions of fibers. We call elements of $M$ labels.

\subsection{The compact space of words}
Let $W$ be the closure of the diagonal image of $A^*$ in the product of
all its finite quotient monoids. There are countably many finite tables
with specified generators up to isomorphism. Thus $W$ is a compact
metrizable monoid. Words embed since singletons are recognizable.
Regular languages extend to clopen sets and every clopen set depends on
finitely many coordinates by compactness. We use the same notation for
a regular language and its extension when the domain is clear.
The product of two clopens is compact and contains the concatenation of
their finite words densely. It is therefore the clopen extension of that
regular concatenation.

Consequently cuts lift along convergence. If $z_k\to xy$, factor $z_k$
in successively smaller clopen neighborhoods of $x$ and $y$ for all
sufficiently large $k$. Two cuts $xy=uv$ are comparable in the sense that
either $x=ut,\ v=ty$ or $u=xt,\ y=tv$ for some $t\in W$. Lift both
cuts to the same approximating finite words, keep one order along a
subsequence and take a limit of the intervening factor. Factors of
finite words are finite by the same argument and isolation. Write
$w^\omega=\lim_k w^{k!}$ and $w^{\omega+1}=w^\omega w$. Eventual
periodicity in each finite quotient gives the limit and its idempotence
for the first power.

Let $\gamma:W\to H$ be the simultaneous continuous extension of all
group coordinates of the basis, with codomain their joint compact
image. The image is a group since $h^{k!-1}\to h^{-1}$ coordinatewise.
The \emph{joint kernel} is the fiber $\gamma^{-1}(1)$ in the compact
completion $W$. For regular $V$ we have
\begin{equation}\label{eq:kernel}
 \gamma(p)=1\quad(p^2=p),\qquad
 \N(V)\ \Longleftrightarrow\ 1\in\gamma(\overline V).
\end{equation}
Indeed the identity cylinders in $\overline V$ have the finite
intersection property exactly when the predicate holds, by finite
products of coordinates. Moreover $\gamma(\overline V)$ is the closure
of $\gamma(V)$. Thus for any finite recognizer $\nu$, extended to $W$,
the labels $m$ with $\N(\nu^{-1}(m))$ are precisely
$\nu(\gamma^{-1}(1))$. Example~\ref{ex:neutral} shows why looking for
a finite word in the joint kernel could miss such a label.

\subsection{Order and cuts}
Write $x\le_i y$ if every $P_i$ test true at $x$ holds at $y$, and
$x\sim_i y$ for mutual comparison, equivalently agreement on $B_i$.
At zero both relations mean equality under $\gamma$.

\begin{lemma}\label{lem:cuts}
Fix $i\ge1$. The preorder $\le_i$ is closed, compatible with
multiplication and contained in $\sim_{i-1}$. At each such positive
index both kinds of cuts lift. If $xy\le_i z$, there is a cut $z=x'y'$
with $x\le_i x'$ and $y\le_i y'$. If $xay\le_i z$ for a letter $a$, we
can require $z=x'ay'$ with the same comparisons. For the same indices,
\begin{equation}\label{eq:power}
 v\le_{i-1}w\quad\Longrightarrow\quad
 w^{\omega+1}\le_i w^\omega v w^\omega .
\end{equation}
At $i\ge2$ the only successor of $\eps$ or a single letter is itself.
At $i=1$ the successors of $\eps$ have exactly group value $1$, and
the successors of $a$ are exactly the words $xay$ with
$\gamma(x)=\gamma(y)=1$.
\end{lemma}

\begin{proof}
Recall why $\Pol(C)$ is a quotient-closed lattice when $C$ is such a
lattice containing the constants. A letter quotient consumes the letter
in the outer gap or as the outer marker if that gap permits $\eps$.
For intersection, interleave the two lists of marks, possibly identifying
equal letters. Each old gap constrains a product of new gaps and markers
to lie in some $L\in C$. Order words by preservation of all two-sided
quotients of $L$. There are only finitely many such quotients and the
mutual classes form a finite ordered monoid. Principal upsets pull back
to intersections of quotients in $C$. Enumerate successful tuples of
classes and replace each by its principal upset, which works by
monotonicity. Intersect the resulting constraints on each new gap.
Ordinary concatenation within $\Pol(C)$ is available by writing $KL$
as the union of $(K/a)aL$ over letters $a$, adding $L$ if $\eps\in K$.
Flattening marked products proves idempotence of $\Pol$.

Boolean operations commute with quotients. Thus all the necessary
closure assertions follow by induction. Clopen tests give closedness,
quotients give compatibility first in finite contexts and then by density
in all contexts, and zero marks give agreement at the preceding level.
For a cut, intersect any finite list of true tests on each side and use
their ordinary or marked product. Compactness of the space of cuts gives
all the tests at once.

For $i>1$ we have $P_i=\Pol(\co P_{i-1})$, where $\co$ takes the class
of complements. The right side contains $B_{i-2}$, hence $P_{i-1}$,
its complements and their lattice closure $B_{i-1}$. The other inclusion
of gap classes is immediate. We can thus test \eqref{eq:power} using
gaps downward closed for $\le_{i-1}$, also at $i=1$ using $B_0$.
For a product with $s$ marks choose a common idempotent exponent $q$
of a finite monoid recognizing the whole product via $\rho$. A test true on $w^{\omega+1}$
is true on $w^{(s+2)q+1}$. Of the $s+1$ copies at positions $kq+1$,
$1\le k\le s+1$, one lies wholly in a gap. For profinite $w$ first
approximate by finite words, then keep the chosen copy and gap fixed
along a subsequence and take limits of the cuts. An empty copy can be
placed at a gap boundary. Replace this copy by $v$. Compatibility and
downward closure preserve the gap condition. The outside exponents are
$kq$ and $(s+2-k)q$, both positive multiples of $q$. Hence in the
recognizing monoid
\[
 \rho(w^{kq}v w^{(s+2-k)q})=\rho(w^\omega v w^\omega).
\]
Equality of these images suffices for \eqref{eq:power}. No finite
exponent is assumed to realize the $\omega$-power in $W$.

Finally $B_1$ contains $\{\eps\}$ by negating all letter occurrences,
so $P_2$ contains the required singletons. At level one use zero marks
at $\eps$ and the marked cut at $\eps a\eps$. Conversely every true
test on $a$ uses at most one mark, so the indicated factorization
suffices.
\end{proof}

The index restriction matters for both cuts. With the trivial basis,
$a\le_0\eps$ gives no marked $a$ in $\eps$. Even for an ordinary cut,
use the unary basis given by parity. Then $aa\le_0\eps$, but the
only cut of $\eps$ in $W$ is $\eps\cdot\eps$, with neither factor odd.

\subsection{The two searches}
The ordered space $X_i=W/{\sim_i}$ is compact metrizable with closed
order by its embedding in the countable product of test truth values.
Write $[x]_i$ for a class. Every connected tree of positive-index
comparisons has a common group value. In the terminology of pointlike
sets (compare \cite{HRS}), call a nonempty $S\subseteq M$
\emph{pointlike at level $n$} if one class in $X_n$ has representatives
of every label in $S$.

\begin{lemma}\label{lem:chain}
A set $S$ is pointlike if and only if every finite string over $S$ is
realized by the labels on a nondecreasing $\le_n$-chain. Covering fails
if and only if one class in $X_n$ meets all of $K,L_1,\ldots,L_d$ in $W$.
\end{lemma}
\begin{proof}
One direction of the chain assertion reuses representatives. Conversely,
repeat a listing of $S$ more times than the size of any prescribed finite
list of positive tests. Each test changes at most once along the chain,
so on a whole copy the truth values agree. Compactness of the product of
the prescribed label fibers gives agreement on all tests.

A class meeting all regions defeats any proposed cover, by clopenness
and constancy on classes. Otherwise each tuple in the compact product of
the regions has two entries differing on a positive test. A finite
subcover supplies finitely many tests. Their Boolean cells meeting $K$
each miss some $L_i$, giving a cover. Empty regions cause no difficulty.
With $d=0$ a cover exists exactly when $K$ is empty.
\end{proof}

Choose one label from each region in all possible ways and test their
sets for pointlikeness. Nonpointlikeness is recognizable by a search.
Enumerate finite lists of positive tests using the recovered coordinates
and check by automata whether any Boolean cell meets all required fibers.
The same compactness argument makes this search complete. To recognize
pointlikeness we must certify the universal chain condition with a
single finite object.

\section{A finite certificate with regular traces}\label{sec:cert}

\subsection{Requests and branches}
An $(n+1)$-request is a single vertex labeled in $M$. Recursively a
$j$-request has a finite nonempty rooted tree of edges of index $j$
as its \emph{skeleton}. At each vertex attach a $(j+1)$-request by
identifying its root with that vertex. Supply one nonnegative integer
$h_j$, called a grade, at the overall root. A $j$-branch is a $j$-request
with just this grade omitted. A child reached by a $j$-edge thus starts
a $j$-branch and carries only grades of indices greater than $j$.
Edge indices are nondecreasing on paths away from the root. A
realization assigns words of $W$ having the prescribed labels, with
parent $\le_j$ child along every $j$-edge. Grades constrain deductions
only.

A transfer $R'\preceq_j R$ preserves the tree, edge indices and labels.
At $n+1$ it is equality. Require $\preceq_{j+1}$ on every local higher
request of the skeleton, and one of the following two conditions.
\begin{enumerate}
\item All grades above $j$ agree at every occurrence and $h'_j\le h_j$.
\item The vector $(\max h_n,\ldots,\max h_{j+1})$ of maxima over the
whole request decreases strictly in lexicographic order. The new $h_j$
is then unrestricted.
\end{enumerate}
A transfer of a $j$-branch applies $\preceq_{j+1}$ at its skeleton
vertices independently.

A \emph{row} $r$ has label $m_r$, vector $(h_n,\ldots,h_1)$ and, for
each $j$, a regular language $L_j(r)$ of $j$-branches. It supports
every $1$-request with those root data and any finite list of permitted
child branches at each index, simultaneously. We use the following
finite grammar format. A state of sort $j$ gives the label, grades
above $j$ and finite sets of allowed child states of each sort $k\ge j$.
Any finite list of allowed children may coexist, with repetitions.
A language is specified by a finite set of starting states. Write
$\odot$ for synchronized product, multiplying labels in order on
identical shapes with the same indices and grades.

\subsection{Computing traces before checking the side conditions}
Guess a finite table of rows with finitely many generator justifications,
possibly none or several for a given row. Process the vectors in
increasing lexicographic order, highest index first. To a generator
with output row $b$ attach a regular \emph{tag} as follows.
\[
\begin{array}{ll}
 \text{atom }c\in A\cup\{\eps\} & \{c\}\\
 \text{promotion from a row }s\text{ of an earlier vector} & V_s\\
 \text{insertion from a row of an earlier vector} & \{\eps\}.
\end{array}
\]
At one vector use its rows as states, together with a fresh initial
state. For each generator add an edge with its tag from the initial
state to $b$, and with the same tag from any row $x$ of this vector
to each row $r$ of this vector satisfying
\begin{equation}\label{eq:edge}
 m_r=m_xm_b,\qquad
 L_j(r)\subseteq L_j(x)\odot L_j(b)\quad(1\le j\le n).
\end{equation}
The language $V_r$ of concatenated tags on paths to $r$ is the trace
language of $r$. A path uses at least one generator, though its word
can be empty. Replace each tag edge by a fresh copy of an automaton for
its language. Earlier vectors are already processed, so every $V_r$ is
effectively regular.

Write $\mathcal N_{\rm tr}=\{r:\N(V_r)\}$ for the computed set of
\emph{neutral} rows. Let $U$ be the language of
$1$-branches obtained by removing $h_1$ from the roots of requests
supported by neutral rows. Use those stripped roots as starting states.
Only now do we check the conditions involving $U$ or neutral rows.
They may refer to any vector.

\subsection{Generator and query conditions}
\paragraph{Atom.}
Require $m_r=\mu(c)$ and every label in branches at $j>1$ to equal
$\mu(c)$. At $\eps$ require $L_1(r)\subseteq U$. At a letter $a$ require
\begin{equation}\label{eq:letter}
 L_1(r)\subseteq U\odot\operatorname{Const}_a\odot U,
\end{equation}
where the middle branch has constant label $\mu(a)$ on the same
shape and grades. Only grades in the finite table are needed.

\paragraph{Promotion.}
Keep the label of the earlier row $s$, strictly increase its root
vector lexicographically and take sublanguages at every index.

\paragraph{Insertion at $i$.}
The earlier row $s$ must be neutral and satisfy
\begin{equation}\label{eq:split}
 m_s^2=m_s,\qquad L_j(s)\subseteq L_j(s)\odot L_j(s)\quad(1\le j\le n).
\end{equation}
Retain the label and grades above $i$, strictly increase $h_i$ and
allow arbitrary lower grades at the root. Take $L_j(r)\subseteq L_j(s)$
for $j\ne i$. Guess a regular language $Z$ of $i$-branches in the same
format and require
\begin{equation}\label{eq:sand}
 L_i(r)\subseteq L_i(s)\odot Z\odot L_i(s).
\end{equation}
For $i=1$ require $Z\subseteq U$. For $i>1$ impose a simultaneous
condition for \emph{every} $D\in Z$ and \emph{every} request $R$
supported by $s$. Form a joined request as follows.
\begin{enumerate}
\item Use the root $b$ of $D$ as new root, keeping $D$ and supplying
grades $h_i,\ldots,h_1$.
\item Retain the root $w$ of $R$ as a child of $b$ at index $i-1$,
keeping its grades at indices $\ge i$ and its child branches at
indices $\ge i-1$. This edge requires $b\le_{i-1}w$, even when $w$
has no children.
\item Move the remaining child branches of $w$, of indices $j<i-1$,
to $b$, allowing a transfer of each.
\end{enumerate}
Some choice of the supplied grades and transfers must give a request
supported by a neutral row. In particular the choice has to accommodate
all the old branches together.

\paragraph{Query.}
Some row $r$ with $V_r\ne\varnothing$ must have $L_n(r)$ containing
every nonempty path labeled over the proposed set $S$.

\begin{lemma}\label{lem:finite}
All the certificate conditions are decidable relative to $\N$.
\end{lemma}
\begin{proof}
On a finite tree compute the set of possible states bottom up. Each
child imposes one condition on the admissible parent states, so a forest
requires only a finite conjunction of flags. Synchronized products use
tuples of states. For the join, mark the new edge to encode the input
pair. The old missing grades are recovered from $s$. At $b$ the
children from $D$ have indices at least $i$ and the moved children have
indices below $i-1$. Guess output grades from the finite table and test
support and transfer, storing the subtree maxima, flags for grade
equality and the recursive local comparisons. Collect all possible
output summaries for the same input tree to eliminate the guess.
Close the resulting finite sets of summaries under adjoining a child
and forming a root. Every reachable summary has a finite witness, and
induction on tree size gives the converse. Inclusion fails exactly when
an accepting input has no accepting output. The path condition is
ordinary finite automaton universality on nonempty strings over $S$.
\end{proof}

\section{Soundness at a common group value}\label{sec:sound}

\begin{proposition}\label{prop:sound}
For every row $r$ of a passing table, every request supported by $r$
can be realized at each common group value $g\in\gamma(\overline{V_r})$.
In particular the queried set is pointlike.
\end{proposition}

\begin{proof}
We first specify a well-founded induction that permits the cyclic side
conditions. Order finite multisets over a well-order by multiplicity at
the greatest entry at which they differ. This order is well-founded,
as one sees by indexing entries by ordinals and summing the corresponding
powers of $\omega$ in decreasing order. Replacing one entry by finitely
many strictly smaller ones decreases the multiset.

Put $W_{n+1}=0$. Weight each vertex of the $j$-skeleton by $W_{j+1}$
of its local higher request. Let $A_j$ be the largest multiset on a
skeleton path beginning at the root and use the lexicographic weight
\[
 W_j=(A_j,\max h_n,\ldots,\max h_{j+1},h_j).
\]
A transfer never increases $W_j$, by induction on the local requests
and the two clauses of $\preceq_j$. Copying branches with the same
shape and grades leaves the maxima unchanged, irrespective of labels.
Deletion can only lower them. If a root entry is replaced by one or two
strictly smaller entries and the other entries of each new path are
bounded by corresponding entries of an old path, then $A_j$ falls
strictly. Compare each new path with its old path and take the finite
maximum. In particular reversing a promotion lowers the weight at the
highest changed index, then at each lower index.

Induct on $W_1$. At a fixed weight first prove the assertion for a
generator at the group value of each finite word of its tag.

\paragraph{Atoms and promotions.}
Use $c$ itself and the constant higher branches. For a branch from $U$,
restore a witnessing grade. Its $1$-paths have lost the original root,
so its weight is smaller regardless of that grade. Use induction at
identity. For $a$ multiply the two resulting realizations around the
constant-letter tree in \eqref{eq:letter}. Lemma~\ref{lem:cuts} puts the
branch root above $a$. For $\eps$ use the identity criterion directly.
A promotion uses the earlier row at the tag's group value by the strict
decrease just proved.

\paragraph{Powering several branches at one root.}
Given a finite list of old branches, use \eqref{eq:split} to split each
one into $k$ old factors for every $k\ge1$. For each prescribed shape
and grades there are only finitely many labelings. Ask for every distinct
factor tree needed for all these splittings as siblings in a single old
request. If it is realized at $w$, multiply the selected factors to serve
a prescribed branch above $w^k$ with exactly its original labels.
Take simultaneous subsequential limits, using $k=t!$ for some branches
and $k=t!+1$ for others. This serves them above $w^\omega$ or
$w^{\omega+1}$, respectively, with root label $m_s$ in both cases.
When the old root is obtained by a join, a moved branch above $b$ may
be used above $w$ since $b\le_{i-1}w$ implies $b\sim_j w$ for $j<i-1$.
Changes of grade do not affect a realization.

\paragraph{Insertion at one.}
Split the new $1$-branches by \eqref{eq:sand}. Each middle branch
restored to a request is smaller by loss of the parent and can be
realized at identity. Collect all flanks and higher branches with the
power repetitions in one old request. Its root grade decreases and its
higher data agree up to copies, so its weight decreases strictly.
Realize it at identity by neutrality of $s$. For each middle root $v$
we have $\gamma(v)=\gamma(w)=1$. Apply \eqref{eq:power}, serving each
new branch by its two flanks at $w^\omega$ around its middle. The common
root is $w^{\omega+1}$, where the higher branches are already available.

\paragraph{Insertion above one.}
If there are no $i$-branches, reverse the change of vector as for a
promotion and use neutrality. Otherwise number the $i$-branches from
$1$ to $t$. By \eqref{eq:split} and \eqref{eq:sand} split branch $k$ in
\[
 L_i(s)^{\odot k}\odot Z\odot L_i(s)^{\odot(t-k+1)}.
\]
Use $t$ consecutive blocks. Put the middle of branch $k$ with its two
adjacent flanks in block $k$ and one remaining factor in each other
block in order. For two branches let $O_{k,j}$ denote old factor $j$
of branch $k$ and $D_k$ its middle. The two blocks are
\[
\begin{array}{c|cc}
 &\text{block 1}&\text{block 2}\\ \hline
 \text{branch 1}&O_{1,1}\,D_1\,O_{1,2}&O_{1,3}\\
 \text{branch 2}&O_{2,1}&O_{2,2}\,D_2\,O_{2,3}
\end{array}
\]
In block one the request for the two flanks of $D_1$ must also include
$O_{2,1}$, since the second branch needs that factor at the same root.
In block two the roles switch. In general, split branches of other
indices into $t$ old factors as well. In column $k$ collect every old
factor, including both flanks, with all power repetitions in one
request $R_k$ supported by $s$. Apply the join to $D_k,R_k$.
The old row $s$ is fixed throughout. The word $w_k$ realizing the
retained root of $R_k$ may depend on the column.

At the new root the local $i$-weight is strictly smaller because the
$i$-paths lost their parent. At the retained old root it is strictly
smaller because the paths and inner grades agree up to copies and $h_i$
decreased. Thus at $i-1$ the original root entry is replaced by two
smaller entries, or just the first for a truncated path. All other
entries agree up to copies. At every lower level the root's local
higher weight has fallen and moved branches have weakly smaller entries
by transfer. Thus the join has strictly smaller $W_1$. Realize it at
identity by induction. In column $k$ the new root word $b_k$ satisfies
$b_k\le_{i-1}w_k$. Equation~\eqref{eq:power} serves the designated
branch above $w_k^{\omega+1}$, and powering serves every other factor
there. Multiply the $t$ realizations on the original shape in column
order. The root $w_1^{\omega+1}\cdots w_t^{\omega+1}$ has label
$m_s^t=m_s$ and group value $1$.

\paragraph{From generators to rows.}
For a finite trace path, split the request backwards along
\eqref{eq:edge}. All generator requests have the same shape and grades
as the original. The generator assertion just established applies to
each of them without an appeal to induction at equal weight. Multiply
their realizations in order. Finally approximate $g$ by images of
finite traces and pass to a limit on the fixed finite set of vertices.
The labels and comparisons persist by closedness. A nonempty query trace
now gives all chains required in Lemma~\ref{lem:chain}, by ignoring
the parent of the queried path.
\end{proof}

\section{Enlargement with a bound on one coordinate}\label{sec:enlarge}

When a sequence of products converges, the limit can acquire new
comparisons. We need a bound on the number of times that information
has to be added. A bound involving \emph{all} the finite data of a
product would be circular later, since some of those data already
depend on the widths we are trying to choose.

Let $B$ be a finite monoid and $D$ a finite monoid with a compatible
partial order. Let $P:W\to D$ be multiplicative, with
$\{u:d\le P(u)\}$ closed for each $d\in D$. We do not require $P$ to
preserve the identity. For compact $F\subseteq W\times B$, denote the
closure of its nonempty products by $\langle F\rangle$.
In $W\times B\times D$ use closed semigroup generation with downward
closure in $D$. Generate $R_0$ from all $(u,b,E)$ with $(u,b)\in F$
and $E\le P(u)$. Generate $R_{t+1}$ from $R_t$ and all
\begin{equation}\label{eq:enlarge}
 (p,b,EP(p)E)\qquad\text{for }(p,b,E)^2=(p,b,E)\in R_t.
\end{equation}
The inequality $E\le P(u)$ persists under products, limits and
\eqref{eq:enlarge}. If $B$ is ordered compatibly we may also allow
decreases in $B$. For an ideal $I$ in $D$ let $\lambda(I)$ be the
largest number of distinct principal ideals $DxD$, $x\in I$, in a
strict chain, with $\lambda(\varnothing)=0$.

\begin{lemma}[Enlargement]\label{lem:enlarge}
If $(u,b)\in\langle F\rangle$, then $(u,b,P(u))\in R_{\lambda(D)}$.
With decreases in $B$ the same holds on the downward closure in $B$
of $\langle F\rangle$.
\end{lemma}

\begin{proof}
Use nested finite clopen congruences $\equiv_d$ forming a neighborhood
base, for example the first $d$ finite coordinates. A block $u$ is
certified at $(t,d,L)$ with colors $(b,E)$ if
\[
 \exists v\equiv_d u\quad (v,b,E)\in R_t,\qquad
 \forall w\equiv_L u\quad P(w)\le E.
\]
Increasing $d$ strengthens the witness requirement, whereas increasing
$L$ weakens the neighborhood requirement. We use three observations.

\begin{enumerate}
\item Given a precision and an arity bound, a single finer precision
allows any word close to a product to be split close to its factors at
the given precision. Recognize all products of at most that many
congruence classes, which are clopen.
\item For fixed $d$, some $L\ge d$ suffices for all $(u,b)\in F$ at
stage zero with first color $b$. Otherwise take counterexamples with
$L\to\infty$ converging along a subsequence to $(p,b)\in F$. In a
neighborhood of $p$ every value is $\le P(p)$ by the closed upper
conditions and finiteness of $D$. Thus $(p,b,P(p))$ serves all late
terms.
\item For fixed $t,N$ there is $d\ge N$ such that if
$u^2\equiv_d u$, $v\equiv_d u$, $(v,b,E)\in R_t$ and $(b,E)$ is
idempotent, then some idempotent $p\equiv_N u$ satisfies
\[
 (p,b,E)\in R_t,\qquad P(w)\le P(p)\quad(w\equiv_d u).
\]
Otherwise take counterexamples for unbounded $d$, keeping the colors
constant. A common subsequential limit of $u,v$ is idempotent, lies in
the closed relation with the required colors and dominates all nearby
values as in the preceding observation.
\end{enumerate}

\paragraph{Uniform product assertion.}
For every $I,t,N$ there exists $d\ge N$ such that for \emph{each}
$L\ge d$ there is a common output threshold $L'$ for every nonempty
sequence of blocks certified at $(t,d,L)$ with second colors in $I$.
Their product is certified at $(t+\lambda(I),N,L')$ with first color
the ordered product of the first colors.

Induct on $I$. The empty case is vacuous. Remove the maximal
principal-ideal classes in $I$, leaving an ideal $I'$ with
$1+\lambda(I')\le\lambda(I)$. Obtain the input precision $N_1$ for
$I'$ at $t+1,N$ by induction. Take $d$ from observation 3 at $t,N_1$.
The order of choices is
\[
 (I,t,N)\ \longrightarrow\ N_1\ \longrightarrow\ d
 \ \longrightarrow\ \text{arbitrary }L\ge d
 \ \longrightarrow\ L'(I,t,N,d,L).
\]
In particular the finite quotient at precision $d$ is fixed before
any loss of precision in the product construction. The output
threshold $L'$ must work independently of the number of blocks.

Apply Simon's factorization forest theorem \cite{Simon} to the finite
colors $(b,E,\rho_d(u))$, where $\rho_d$ is the quotient map for $\equiv_d$. There is a tree of uniformly bounded height $a$
with binary nodes and nodes whose children all have the same idempotent
color. The height may depend on $B$ and $d$. Call a block unchanged
when it keeps its original product colors and a certificate at $t,d$,
with the threshold allowed to increase. At a binary node two unchanged
children combine by observation 1.

\paragraph{Compressing a homogeneous run.}
Process each maximal run of unchanged children at a homogeneous node.
Lengths one and two use at most a binary product. For a longer run write
$u=xmy$ with $x,y$ the end children. The common idempotent color is
$(b,E,\rho_d(u))$, also the color of $m$. Observation 1 lets every
sufficiently close word split into $x'm'y'$ with
$P(x'),P(y')\le E$ and $m'\equiv_d u$. If all these nearby values
are $\le E$, multiplying the witnesses keeps the run unchanged.
Otherwise apply observation 3 to the product witness. At precision
$N_1$ replace the run by the stage $t+1$ witness at $p$ with colors
$(b,G)$, where $G=EP(p)E$. The three-factor split shows that $G$
dominates every nearby value. Since $E\le P(p)$ and $E^3=E$, we have
$E\le G$. The escaping value gives strict inequality.

We have $G=EGE$. If $E\in DGD$, sandwiching a factorization by $E$
expresses the identity of $EDE$ as a product with factor $G$.
In a finite monoid a right inverse is an inverse, by bijectivity of
left multiplication, so every factor of such a product is a unit.
A unit above the identity equals it by taking successive powers until
returning to the identity. This contradicts $E<G$. Consequently
$DGD\subsetneq DED$, and the replacement has second color in $I'$.

\paragraph{Bounding the remaining products.}
Keep the partitions of children already containing replacements.
Process just the intervening unchanged runs. At height $s$ either a
node is unchanged or its partition has at most $s$ unchanged blocks at
each end and at most $2s$ between successive replacements. Indeed an
end gains at most one run, and two facing ends have at most one
intervening run. The estimates also hold at binary nodes. A single
threshold increase per height suffices, since compression of arbitrarily
long runs used only three factors.

If there is a replacement at the root partition, absorb the remaining
unchanged strings into adjacent replacements. Each group uses at most
$4a+1$ blocks. Observation 1 gives a common threshold for these products
at stage $t+1$ and precision $N_1$, with second colors in $I'$ by the
ideal property. Invoke the induction hypothesis at this threshold.
An unchanged root already suffices. This proves the uniform assertion.

In fact, for nonempty $I$ the same proof costs at most
$\lambda(I)-1$ extra stages. When $\lambda(I)=1$, a replacement is
impossible since it would have to lie in $I'=\varnothing$. The root
is then unchanged. For greater height, if a replacement occurs then
$I'$ is nonempty and its improved bound costs at most
$\lambda(I)-2$ further stages. We retain the simpler bound in the
lemma and in the grid construction. One stage can already be
necessary at height two. Take $F=\{(a,1)\}$ on a unary alphabet with
$B$ trivial. In the two-element monoid $D=\{1,0\}$ with absorbing
zero and order $1<0$, put $P(u)=1$ for finite words and $P(u)=0$
otherwise. This is multiplicative since factors of finite words are
finite, and the infinite words form a closed set. At stage zero only
the color $1$ is available, while $P(a^\omega)=0$. The idempotent
enlargement supplies it at stage one.

Apply the uniform assertion at $I=D,t=0$ and use observation 2 at its input precision.
Approximate $(u,b)\in\langle F\rangle$ by a finite product at the output
threshold, raised to at least $N$. Its certificate dominates $P(u)$
and has a witness $N$-close to $u$. Decrease to $P(u)$ and let $N$
tend to infinity. Closedness proves the claim at the fixed stage
$\lambda(D)$. Allowing decreases in $B$ only enlarges the stages and
gives the stated extension.
\end{proof}

\section{Finite descriptions of simultaneous comparisons}\label{sec:grid}

We now construct finite sets of colors. A color records a label, grades
and permissions for whole branches. Its truth at a word will be a
closed condition. The central point is to make truth compatible both
with cutting a word and with changing the size of the finite description.

\subsection{Templates and products}
A \emph{grid} fixes widths $K_j\ge1$ and grade caps $G_j\ge0$ for
$1\le j\le n$. A width bounds the total number of vertices of a
template. Requests may have arbitrary size. Start with $C_{n+1}=M$
ordered by equality. At step $j$ a template is a rooted tree of at most
$K_j$ vertices marked at each vertex by a nonempty set of $C_{j+1}$
colors. A weak map sends the root anywhere and a child to its parent's
image or a descendant of that image. Siblings may be identified.
Write $T\le T'$ when such a map sends every color to a dominating color
in the marking at its image.

Let $D_j$ consist of all downsets of this preorder, including the empty
one, ordered by inclusion. Put
\[
 C_j=\{(a,E,h):a\in C_{j+1},\ E\in D_j,\ 0\le h\le G_j\}.
\]
Append $h$ to the outer vector of $a$. Compare and multiply colors
only at equal vectors, componentwise, keeping the vector. At a fixed
vector this gives the monoid $M\times D_n\times\cdots\times D_j$ using
the following product on $D_j$.

For $E,F\in D_j$ take templates from $E,F$ on a common shape. At each
vertex put all products of colors of matching vectors from its two
markings. Discard results having an empty marking and take downward
closure. A template belongs to $EF$ exactly when it is dominated
\emph{on its own shape}, vertex by vertex, by such a product. Indeed
pull both factors back along the witnessing weak map. The pulled-back
factors remain in their downsets. Thus either bracketing of a triple
product tests coverage by triples of matching vectors. Intermediate
decreases can be eliminated by monotonicity. This proves associativity.
The unit is generated by the one-vertex template marked by all the
higher units at their various vectors. It copies to any shape, and
smaller choices produce only smaller results.

A top color supports its own label. A color $(a,E,h)$ supports a
$j$-request if its grade is $h$, its local higher root request is
supported by $a$ and every $j$-child branch lies in $\LL_j(E)$.
A $j$-branch belongs to $\LL_j(E)$ if its skeleton maps weakly to a
template of $E$ and each local higher request is supported by some
color at the image. This is a grammar of the form in
Section~\ref{sec:cert}. A state remembers a template vertex and a
chosen color. On $j$-edges it allows stays and descents, and on larger
indices it invokes the higher permissions of that color. Any vertex
can be initial. Decreasing colors removes permissions.

\begin{lemma}\label{lem:grammar}
A request supported by a product color splits into requests supported
by its factors. In particular
\begin{equation}\label{eq:grammar}
 \LL_j(EF)\subseteq\LL_j(E)\odot\LL_j(F).
\end{equation}
\end{lemma}
\begin{proof}
Induct downwards from label multiplication. On a witnessing template
use the product description on its own shape. Keep the weak map from
the entire branch. At every occurrence choose a dominating product
color and split the local higher request by induction. Domination of
labels means equality. Repeated occurrences of the same vertex may
choose different factors. This proves the branch assertion, and including
the local higher root gives the request assertion.
\end{proof}

\subsection{Restriction and pruning}
For nested grids $g\le g'$ lift colors componentwise, templates
vertexwise, and downsets by taking the large downward closure of the
lifted generators. Denote lifts by $\iota$. Restrict by
$\pi E=\{T:\iota T\in E\}$ on small templates, and componentwise on
colors when the outer vector fits. Then on matching vectors
\begin{equation}\label{eq:adj}
 \pi\iota=\mathrm{id},\qquad
 \iota c\le c'\ \Longleftrightarrow\ c\le\pi c'.
\end{equation}
Indeed start at the label coordinate. At each step the comparison of
lifted templates follows vertexwise from that of colors. The downset
assertion follows from the definition of restriction. This proves the
identities by induction, including order reflection of lifts. Lifts
compose because all extra generators introduced at intermediate steps
are smaller.

Restrictions preserve products. Given a lifted template in a large
product, keep on its own shape only the pairs needed to cover its
markings. Their vectors fit the small grid. Restrict the pairs using
\eqref{eq:adj} and product preservation at the higher step. Conversely
lift the small factors. Their products dominate the lifted products by
\eqref{eq:adj} and the higher identity
$\pi((\iota a)(\iota b))=ab$. Units restrict to units by the equality
requirement on vectors.

A \emph{description} of a color now consists of its label, grades and
finite lists of generating templates recursively marked by descriptions
of higher colors. Evaluating it in a larger fitting grid gives precisely
its lift. Comparison is independent of the common fitting grid.

A support can be pruned to use only grades occurring at the corresponding
indices in its request. Keep one witnessing template for each branch
and in that template keep only the image of the skeleton. Use the
nearest retained ancestor as parent. The image of the skeleton root is
the new root. Keep only the chosen colors for the separate occurrences,
recursively pruning them to their local requests. Prune the higher root
data as well. This decreases the descriptions and never increases
width.

\subsection{Profiles and truth}\label{sub:profiles}
At a fixed higher vector $\alpha$ we will have a compact downward-closed
semigroup of \emph{true pairs} $(u,a)$ generated with decreases by a
compact family $F_{j+1,\alpha}$. Its splitting property says that truth
at $xy$ gives true factors at $x,y$ with the same vector whose product
dominates the stated color. At the top use the graph of $\mu$, generated
as a closed semigroup by the pairs for $\eps$ and letters. Splitting
holds there.

Define the profile $\Pi_j(u)$ to consist of templates admitting an
increasing assignment of classes in $X_j$ with root above $[u]_j$,
such that each color at a vertex is true at \emph{some representative}
of its assigned class. Colors at one vertex may use different
representatives. These profiles are downsets. Membership of a fixed
template is closed in $u$, by projecting a compact set of finitely
many witnesses.

\begin{lemma}[Simultaneous cuts]\label{lem:profile}
Assuming splitting at the higher vectors, we have
\begin{equation}\label{eq:profile}
 \Pi_j(xy)=\Pi_j(x)\Pi_j(y).
\end{equation}
\end{lemma}
\begin{proof}
Multiplication of class assignments and of representatives on the same
shape gives inclusion from right to left. For the converse, the
difficulty is that splitting different representatives just once need
not give the same class on each side of the cut.

Enter the root with $x,y$ and, in general, a vertex with two factors
whose product is below its assigned class. Cycle indefinitely through
a list of representatives witnessing all colors at that vertex. At
each step lift the current cut to the next representative by
Lemma~\ref{lem:cuts} and split its higher color there. On each side the
successive factors increase for $\le_j$. Each positive test is eventually
constant on that side. Thus all subsequential limits there lie in one
class. For each listed color take a limit of its pairs of factors on a
subsequence with the finite factor colors fixed. They are true at the
limits by closedness, and their words multiply into the assigned class.
This gives common left and right classes for all occurrences at the
vertex. Use any one limiting pair as incoming factors at each child.
Recursion over the finite tree gives the two required templates.
\end{proof}

Apply Section~\ref{sec:enlarge} with the fixed higher monoid as $B$,
$F=F_{j+1,\alpha}$, $D=D_j$ and $P=\Pi_j$, allowing decreases in both
finite components. Denote the stages by $R_{j,\alpha,t}$. Declare
$(a,E,t)$ true at $u$ if $(u,a,E)\in R_{j,\alpha,t}$. At stage zero
the generating family consists of the higher family with arbitrary
$E\subseteq\Pi_j(u)$ attached. At stage $t+1$ use the old relation
and \eqref{eq:enlarge}, including all decreases. These families are
compact. For example, $G\subseteq E\Pi_j(p)E$ is a finite union of
closed conditions $D'\subseteq\Pi_j(p)$ over $D'$ with
$G\subseteq ED'E$.

Truth projects to higher truth, forces the right label and
$E\subseteq\Pi_j(u)$, and persists as the root's $j$-grade increases.
By Lemma~\ref{lem:enlarge}, for every higher color $a$ true at $u$,
\begin{equation}\label{eq:full}
 (a,\Pi_j(u),t)\text{ is true at }u
 \qquad(|D_j|\le t\le G_j).
\end{equation}
A grid is \emph{sufficient} when $G_j\ge |D_j|$ at every index. The cap
can be chosen after the width and all higher data. Stages at one index
can also be constructed beyond the retained cap.

\subsection{Splitting and coherence}
\begin{lemma}\label{lem:cohere}
Truth has the splitting property at every vector. At each fixed word
and common vector, profiles restrict exactly, and true colors and
generating families restrict onto their smaller counterparts, even
for grids that are not sufficient.
\end{lemma}
\begin{proof}
For splitting it suffices to split generators within the true relation.
For finite products compare the proposed cut with successive factor
boundaries, split the factor it cuts and attach the others on the
appropriate sides. For limits lift the cut and pass to convergent
subsequences of colored factors. A decrease preserves domination.

Unroll the generating family at vector $(h_n,\ldots,h_j)$. At the zero
vector generators are atoms with coordinates below their profiles.
A cut splits off $\eps$, so use full profiles on the pieces and
\eqref{eq:profile}. Otherwise let $i\ge j$ be the least index with
positive grade. The family at $i$ consists of old true colors at grade
$h_i-1$ and their idempotent enlargements, with decreases. Below $i$
arbitrary coordinates below the profiles have been attached at grade
zero. Split old colors at their preceding stage. Each resulting factor
is itself an old generator at the new grade, so we can attach full
lower profiles there at grade zero. This uses induction on the stage
if $i=j$, and the higher assertion if $i>j$.

For an enlargement at $p^2=p$, work before decreases. Write $e$ for
the old idempotent color at the new vector with full lower coordinates,
and $f$ for its enlargement. Then $ef=fe=f$ by
\eqref{eq:enlarge} and \eqref{eq:profile}. For $p=xy=pp$, comparison
of cuts gives $px=x$ or $yp=y$. Split $e$ as in the old case and
multiply $f$ onto the far left or far right, respectively. The two
words remain fixed and the resulting product dominates $f$. This
completes the downward induction for splitting.

For restriction induct down on indices and up on stages. Witnesses
for lifted templates restrict. Conversely a small true color has a
true lift by surjectivity at the higher step, \eqref{eq:adj} and
weakening. Thus profiles restrict exactly, and so do stage-zero
generators. Continuous projection commuting with multiplication
commutes with closed generation by compactness, and \eqref{eq:adj}
handles downward closure. This gives a preimage of an arbitrary old
triple, with no multiplicative requirement on the choice of preimages.
For \eqref{eq:enlarge} we need an idempotent preimage. Given a small
idempotent triple at $p$, choose any true preimage over that same
word. Take its idempotent power in the old relation. Since $p^2=p$
the word stays fixed, and the small triple also stays fixed under
every positive power. Enlargement commutes with
restriction by the product and profile identities. This proves
surjectivity at the next stage.
\end{proof}

Comparing two grids through their componentwise maximum proves
independence of truth for each finite description.

\section{A grade bound independent of the widths}\label{sec:bound}

The estimate $|D_j|$ in \eqref{eq:full} grows with the grid. We need
a different estimate near a fixed word when the higher grades are
bounded. We obtain it by recognizing the entire profile of that word
in one finite ordered monoid.

\subsection{Descriptions and their downsets}
A quasiorder is a well-quasi-order (wqo) if every infinite sequence has
an increasing pair in sequence order. Every upward set then has a
finite basis, by successively choosing elements outside the upsets
already covered. Every infinite sequence has an infinite nondecreasing
subsequence. To see this, color pairs by whether the earlier entry is
below the later one. Repeatedly select one index and an infinite tail
of one color from that index, then retain infinitely many selected
indices of a common color. The bad color is impossible. Finite products
and finite disjoint sums of wqos are therefore wqo.

Write $\Fcal X$ for finite subsets ordered by domination, $\Ucal X$
for nonempty finite rooted trees labeled in $X$ under weak maps
increasing labels, and $\Dcal X$ for \emph{all} downsets under inclusion.
Here domination of $E$ by $F$ means that every member of $E$ is below
some member of $F$. We need a separate assertion for full downsets,
since it cannot be inferred from the wqo property alone.

\begin{lemma}\label{lem:wqo}
The joint property that $X$ and $\Dcal X$ are wqo is preserved by
finite products, finite disjoint sums, $\Fcal$ and $\Ucal$.
\end{lemma}
\begin{proof}
First $\Fcal X$ is wqo when $X$ is. From a bad sequence of finite sets
choose an element of the first missed by infinitely many later sets.
Iterating on that subsequence gives a bad sequence in $X$. For trees,
choose at each position a smallest tree admitting a bad continuation
after the preceding choices. The collection of their immediate child
subtrees is wqo. Otherwise a bad sequence of those subtrees would have
a subsequence with strictly increasing parent indices, since finitely
many parents contribute only finitely many children. Replace the tail
from its first parent by this subsequence. The sequence remains bad,
since a comparison into a child gives one into its parent, contradicting
minimality. Now compare root labels together with finite sets of child
subtrees. An increasing pair gives a weak map, a contradiction.

For downsets of $X\times Y$, distribute the complements of the upsets
of a finite forbidden basis. This writes every downset as a finite
union of rectangles of downsets. Use the finite-set assertion on
$\Dcal X\times\Dcal Y$. Disjoint sums work componentwise.
A downset of $\Fcal X$ is a finite union of families $\Fcal V$ with
$V\in\Dcal X$. To avoid dominating a forbidden finite set one must
miss the upset of some element of it. Choose such an element for each
member of a finite forbidden basis and intersect the resulting allowed
downsets. An empty forbidden set gives the empty family. The same
argument applies to nonempty finite subsets.

Finally represent a downset of $\Ucal X$ by a finite family of trees
labeled in $\Dcal X$. Such a tree accepts a source if a weak map places
each source label in the corresponding downset. To construct the
family, list all rooted subtrees of a finite forbidden basis. At a
vertex of an allowed tree record which listed trees map into the
subtree there. Order the finitely many occurring records by reverse
inclusion. At each record allow the downward closure of all labels at
its occurrences. Every allowed tree maps increasingly into this order.

Conversely, if a listed tree maps to the order with root at record
$s$, it belongs to $s$. Choose an occurrence of $s$ dominating its root
label. By induction the child subtrees belong to the corresponding
child records and hence to $s$. Attach their maps independently below
or at that occurrence. Thus no forbidden tree maps to the order.
Unfold the order into trees of strict chains starting at every record,
labeling a chain by the downset at its endpoint. Equality steps stay
at the same vertex. This gives the required representation. Domination
in $\Fcal\Ucal(\Dcal X)$ implies inclusion of represented downsets by
composition, proving the last assertion.
\end{proof}

Starting with finite labels and bounded grades, the descriptions of
Section~\ref{sec:grid} use only these operations. Thus the descriptions
of colors and templates at bounded grades, allowing every finite width,
and their full downsets are wqo.

\begin{corollary}[Persistence]\label{cor:persist}
Fix $u$ and bounds on all grades. In a neighborhood of $u$, every true
color admitting such a bounded description is true at $u$, uniformly
over fitting grids. The same holds for support of bounded-grade
requests by true colors.
\end{corollary}
\begin{proof}
The descriptions false at $u$ form an upset by coherence and weakening.
Exclude its finite basis by closedness of the individual truth conditions.
For requests, prune the witnessing colors first.
\end{proof}

\subsection{A finite quotient for one entire profile}
Fix $u,j$ and bounds $\beta$ on all higher grades, including nested
occurrences. Let $X$ consist of the raw $j$-template descriptions at
these bounds, of arbitrary finite widths. The ordered monoid
$D^\infty=\Dcal X$ is the inverse limit of the $D_j$ with these exact
higher caps and all widths. In fact a downset gives its finite tests
by restriction. Conversely read membership of each finite description
in any fitting coordinate. Equation~\eqref{eq:adj} gives independence
and downward closure. Products and units agree under restriction.
The compatible tuples form a closed subspace of a countable product
of finite monoids, so the space is compact and multiplication continuous.
Write $\pi_g$ for a coordinate. The profiles give a multiplicative
$P^\infty(x)$ by coherence. For every $s$ the condition
$s\subseteq P^\infty(x)$ is closed, being the intersection of its
finite tests.

Put $U_0=\up P^\infty(u)$. Order elements by the syntactic preorder
\[
 a\sqsubseteq b\quad\Longleftrightarrow\quad
 \forall x,y\in D^\infty\quad (xay\in U_0\ \Longrightarrow\ xby\in U_0).
\]
This compatible preorder coarsens inclusion and has finite index.
Indeed the successful triples $(x,a,y)$ form an upward set in a product
of three wqos by Lemma~\ref{lem:wqo}. Which middle entries of a finite
basis lie below $a$ determines the answer in every context. Quotienting
by mutual implication gives a monotone homomorphism
$\phi:D^\infty\to Q$ to a finite ordered monoid. Taking the identity
context yields
\begin{equation}\label{eq:detect}
 \phi(s)\ge\phi(P^\infty(u))\quad\Longrightarrow\quad
 s\supseteq P^\infty(u).
\end{equation}
Each $\{s:\phi(s)\ge q\}$ is a finite union of principal upsets by the
wqo property, hence closed by the coordinate description. Its inverse
image under $P^\infty$ is also closed. We do not need continuity of
$\phi$.

\begin{lemma}[Uniform grade bound]\label{lem:bound}
There is $H=H(u,j,\beta)$ with the following property in every sufficient
grid. Suppose the local higher root request is supported at $u$ and
each $j$-child branch belongs to $\LL_j(\Pi_j(u))$, with all higher
grades in these data bounded by $\beta$. Then their combined request
is supported at $u$ at grade $\min(G_j,H)$ and every larger allowed grade.
\end{lemma}
\begin{proof}
First use grids with higher caps exactly $\beta$, even if insufficient.
At any fixed higher vector use the actual $B,F$ of
Section~\ref{sub:profiles}. Compare the actual stages with auxiliary
stages from Section~\ref{sec:enlarge} using $Q,\phi P^\infty$.
For each auxiliary triple $(x,a,q)$ at stage $t$ there exists
$s\in D^\infty$ with
\begin{equation}\label{eq:lift}
 q\le\phi(s),\qquad (x,a,\pi_g s)\in R_{j,\alpha,t}.
\end{equation}
This property is closed by compact projection and the closed upper
conditions. It is preserved by multiplication and decreases. Initially
use $P^\infty(x)$. At an idempotent auxiliary triple $(p,a,q)$ replace
a witness by its idempotent power. Indeed $q=q^{k!}\le\phi(s^{k!})$,
and the actual triple with the powered projection stays at the same
stage over the fixed $p$, since $p^2=p$ and $a^2=a$. Closedness
preserves both conditions at the limit. With $s$ now
idempotent, $sP^\infty(p)s$ witnesses the enlarged triple by
\eqref{eq:enlarge}. This proves \eqref{eq:lift} inductively.

Lemma~\ref{lem:enlarge} at stage $H=\lambda(Q)$ supplies
$(u,a,\phi(P^\infty(u)))$ for every true higher $a$ at $u$.
By \eqref{eq:detect}, \eqref{eq:lift} and weakening, the entire finite
profile is then available. The bound is independent of the widths,
$B,F$ and the higher vector. The finite context quotient $Q$ proves
existence of this bound. The search enumerates finite certificates
directly, without constructing $Q$ or computing $\lambda(Q)$.

In a general sufficient grid, if $G_j<H$ use \eqref{eq:full}.
Otherwise prune the higher root color and all witnessing branch
templates to the grades actually used. By coherence they work at the
same widths with higher caps exactly $\beta$, comparing via a common
larger grid when necessary. Apply the result there, weaken to the
downset generated by these pruned templates, and transfer the description
back by coherence. Retention of the preceding stage gives every larger
grade.
\end{proof}

\section{Transporting whole forests}\label{sec:transfer}

To attach a new predecessor to a forest, we will sometimes have to move
its root to a limit word. The difficulty is uniformity in the number of
children and in their grades. We first handle the classes on an
increasing tree and then the data at their representatives.

\begin{lemma}[Compact order]\label{lem:compact}
Let $X$ be compact metrizable with closed partial order and give each
$x$ an open neighborhood $O_x$. At every $p$ there exist a finite
$F\subseteq\up p$ and a neighborhood $V$ of $p$ such that each finite
increasing tree of points rooted in $V$ admits an increasing relabeling
into $F$ in which every old point $x$ lies in $O_y$ for its new point $y$.
\end{lemma}
\begin{proof}
Call a point good if it has the indicated witnesses. If there are bad
points, there is a maximal bad point. Start at any bad point, run through
a countable open base and at each step move to a weakly larger bad point
in the current open set if possible. A subsequential limit $p$ lies
above the entire sequence by closedness. If it were good, its witnessing
neighborhood would contain a member of the sequence, and the witnesses
would work for that member. A strictly larger bad point would have a
basic neighborhood disjoint from $\down p$ and would have forced a
move there. This proves maximality.

For maximal bad $p$, cover $\up p$ by $O_p$ and the witnessing
neighborhoods of all strictly larger points. Take a finite subcover
including $O_p$, with union $U$. There is a neighborhood $V\subseteq O_p$
of $p$ on which $\up x\subseteq U$, by projecting the compact set of
pairs $x\le y$ with $y\notin U$. Relabel by $p$ until a branch first
leaves $O_p$. At each exit use a selected good neighborhood to relabel
the entire subtree. The union of the finitely many target sets and
$\{p\}$ works for $p$, a contradiction.
\end{proof}

Here is how we choose neighborhoods in $X_j$. Suppose data near each
word $z$ can be transported to $z$ with a bound depending on $z$.
Cover a class $c$ by finitely many such open neighborhoods centered
in the class and denote their union by $U$. For the quotient map
$\rho:W\to X_j$ set
\[
 O_c=X_j\setminus\rho(W\setminus U).
\]
This is open, contains $c$, and every representative of a point of
$O_c$ belongs to $U$. Different occurrences at a vertex may therefore
be transported to different representatives of the same new class,
with a common finite bound.

\begin{lemma}[Transfer]\label{lem:transfer}
Fix $u$, $j-1\le r\le n$ and bounds on grades above $r$. Uniformly over
sufficient grids, for every $v$ in some neighborhood of $u$, every
$j$-request $R$ supported at $v$ and respecting these bounds admits
$R'\preceq_j R$ supported at $u$ in the same grid. All grades above $r$
stay fixed and all output grades have a common finite bound.
\end{lemma}
\begin{proof}
Induct downwards from $n+1$, where labels are locally constant. At
$r=j-1$ use Corollary~\ref{cor:persist}. For $j\le r$ first deduce
the following branch assertion from the result at $j+1$. Each
$j$-branch permitted by $\Pi_j(v)$ near $u$ with the stated bounds
can be transferred into $\LL_j(\Pi_j(u))$, preserving grades above
$r$ and bounding the outputs.

Indeed use the class neighborhoods just constructed from the result at
$j+1$. Apply Lemma~\ref{lem:compact} at $[u]_j$ to the class tree of a
witnessing template with $[v]_j$ adjoined as temporary root. Transport
each local higher request at every occurrence to a representative of
its new class. Collect the required true colors at each template vertex,
deleting unused vertices as in pruning. This uses no additional width.
Take the maximum over the finitely many target classes and their
chosen centers. The temporary root is discarded.

For a whole request start with $k=r$. While $k>j$, apply the result at
$j+1$ to the local higher root and the branch assertion to the
$j$-children with cutoff $k$. Truth supplies the higher projection
and the profile permissions. Let $b$ bound all output grades. If the
maximum input grade at $k$ exceeds $b$, perform these transfers.
The vector of maxima decreases strictly because grades above $k$ were
preserved. Combine the new root and branches by Lemma~\ref{lem:bound}
with higher bound $b$. The second clause of $\preceq_j$ allows the
reset of $h_j$. Otherwise keep the entire input unchanged for now, add
$b$ as a bound at $k$ and proceed to $k-1$.

Once all higher grades are bounded by some $\beta$, use the root and
branch assertions at cutoff $j$, preserving all higher grades. If
$h_j>H(u,j,\beta)$, lower it to $H$ by Lemma~\ref{lem:bound}.
If $h_j\le H$, use persistence on the entire bounded request unchanged.
Intersect the finitely many neighborhoods and maximize the output
bounds over the cases. This argument also accounts for a large grade
on a short branch away from any maximal path. In particular the branch
assertion with $r=n$ requires no initial bounds.
\end{proof}

\section{Completeness of the trace certificate}\label{sec:complete}

In a sufficient grid take as rows all $C_1$ colors true at some word,
using the grammar of Section~\ref{sec:grid}. A true color supports only
requests realizable at the word where it is true. Indeed recursively
choose the higher representatives specified by the assignments of
classes in its witnessing templates. Comparisons of classes give the
required comparisons on edges.

Keep two sets of rows distinct throughout this construction. Put
\[
 \mathcal N_{\rm sem}
 =\{r:\text{$r$ is true at some $u\in\gamma^{-1}(1)$}\},
 \qquad
 \mathcal N_{\rm tr}=\{r:\N(V_r)\}.
\]
Semantic neutrality depends only on the grid. We use
$\mathcal N_{\rm sem}$ for all required neutral witnesses while
choosing the justifications. Only after installing their tags will we
deduce $\mathcal N_{\rm sem}\subseteq\mathcal N_{\rm tr}$ from the
trace transitions. This order avoids a circular appeal to soundness.

\subsection{Carrying a marked cut through a template}
A branch in $\LL_1(\Pi_1(\eps))$ is supported, after restoring
$h_1=G_1$, at some word of group value $1$. Take the representative
$v$ for the chosen higher color at the image of its root. Since
$\eps\le_1 v$, Lemma~\ref{lem:cuts} gives $\gamma(v)=1$. The template
subtree there witnesses all remaining $1$-children above $v$. Attach
$\Pi_1(v)$ to the higher color by \eqref{eq:full}.

Now take any template in $\Pi_1(a)$ for a letter $a$. Use the argument
of Lemma~\ref{lem:profile} with a marked cut, entering the root with
$\eps a\eps$. While cycling through a vertex's representatives lift
$xay$ to $x'ay'$ with $x\le_1 x'$ and $y\le_1 y'$. The middle letter
persists at every step and on passing to a child. Split each higher
color twice into true factors at $x',a,y'$. On each side all outer
factors again yield a single limiting class for all colors at that
vertex. Keep the finite factor colors fixed on the respective
subsequences and take limits. We obtain two templates of the original
size in $\Pi_1(\eps)$, and every required marking is dominated by a
triple product with middle color true at $a$.

Pull these triples through the weak map of a branch expansion and split
its local higher requests by Lemma~\ref{lem:grammar}. The middle labels
are constant. Indeed each local middle request is realized at $a$,
and all its comparisons have index at least two. Thus the branch splits
into two branches from $\LL_1(\Pi_1(\eps))$ around the constant label
$\mu(a)$. The preceding paragraph proves \eqref{eq:letter} using
stripped roots from $\mathcal N_{\rm sem}$, as well as the empty atom test. All higher
branches of an atom are constant by Lemma~\ref{lem:cuts}. A cut chosen
only for the first word would give no such guarantee at descendants.

\subsection{The simultaneous join at identity}
For an idempotent $p\in W$ and an idempotent true $C_i$ color
$a_i=(a,E,h_i)$ at $p$ with $h_i<G_i$, attach the full profiles
$\Pi_j(p)$ at grades $G_j$ for $j<i$. The resulting old row $s$ is true
at $p$ by \eqref{eq:full} and belongs to $\mathcal N_{\rm sem}$ by
\eqref{eq:kernel}.
All its coordinates are idempotent by \eqref{eq:profile}, giving
\eqref{eq:split} by \eqref{eq:grammar}. Take
$Z=\LL_i(\Pi_i(p))$. The enlargement $E\Pi_i(p)E$ with grade $h_i+1$
and lower grades reset to zero satisfies \eqref{eq:sand}. Its lower
permissions can be decreased from the old full profiles.

For $D\in Z$ choose a template, class assignment and expansion. At the
image of its root let $v$ witness the selected color $c\in C_{i+1}$.
Since $p\le_i v$, we have $v\sim_{i-1}p$ and $\gamma(v)=1$.
The template subtree there serves all $i$-children above $v$. Thus
\begin{equation}\label{eq:restore}
 (c,\Pi_i(v),G_i)\ \text{is true at }v
 \quad\text{and supports the restored }i\text{-request}.
\end{equation}
For $i=1$ this supplies the required row in $\mathcal N_{\rm sem}$.

\begin{lemma}\label{lem:width}
Fix $i>1$ and all widths and sufficient caps at indices $\ge i$.
There exists a threshold $K_*$ depending only on these data such that
for every $K_{i-1}\ge K_*$ and every sufficient completion below $i$,
the following holds. For every applicable idempotent pair $p,a_i$,
every $D\in Z$ and every request $R$ supported by the associated old
row $s$, some allowed join is supported by a row in
$\mathcal N_{\rm sem}$. The threshold is independent of the cap
$G_{i-1}$, all widths and caps below $i-1$, and the sizes of the
expansions witnessing $D$ and $R$.
\end{lemma}
\begin{proof}
Suppose there are failures with $K_{i-1}\to\infty$. In each grid take
a failing pair $D_t,R_t$ and witnesses $p_t,v_t$ as above. Pass to a
subsequence converging to $p,v$. The upper grids are fixed and finite,
so keep $a_i,c$, the template witnessing $D_t$ and the image of its
root fixed. Take simultaneous limits of all its finitely many
representative witnesses, using $v_t$ for the distinguished color.
We fix only this finite upper template and its marks. The expansions
and the lower grids may vary without any bound.
Then $a_i$ is true at $p$, $c$ at $v$, and $v\sim_{i-1}p$. The same
subtree is satisfied above $v$. Hence \eqref{eq:restore} at $v$ serves
all $D_t$ on this subsequence regardless of the sizes of their
expansions. Since $p$ remains idempotent, $\gamma(v)=\gamma(p)=1$.

Apply Lemma~\ref{lem:compact} at $[p]_{i-1}$ in $X_{i-1}$ with
neighborhoods preserving all needed $C_i$ colors. Such neighborhoods
exist by closedness of each of the finitely many truth conditions
and the class construction in Section~\ref{sec:transfer}. This yields
a finite set $F$ of classes above $[p]_{i-1}$. For late $t$ every
forest of templates assigned above $p_t$ can be relabeled increasingly
into $F$ preserving the marks. Adjoin $[p_t]_{i-1}$ as temporary root
to apply the lemma. Omit classes without usable colors for actual
vertices.

The retained old root needs an extra vertex. We cannot assume that any
of the old templates has room for it. Instead make a new template rooted
at $[p]_{i-1}$ with mark $\{a_i\}$. Beneath it attach all trees of
strict chains in $F$ starting anywhere, marking each chain by all
colors true at representatives of its last class. Its size is fixed
and eventually fits $K_{i-1}$. It is satisfied above $v$. It serves the
retained old root, its full higher request and \emph{all} its
$(i-1)$-children at once. For each child map the relabeled expansion
into the chain tree by recording strict increases and staying put at
equalities. Arbitrarily many children can reuse the same tree.

At $j<i-1$ each old branch is permitted by $\Pi_j(p_t)$. The branch
assertion of Lemma~\ref{lem:transfer} at $p$ with cutoff $n$ works
for all late $t$ simultaneously in their own grids. Move the resulting
branches to $v$, since $p\sim_{i-1}v$ implies $\Pi_j(p)=\Pi_j(v)$.
Starting with \eqref{eq:restore}, attach all lower profiles at $v$
with grades $G_j$ for $j<i$ by \eqref{eq:full}. The resulting row
belongs to $\mathcal N_{\rm sem}$ and supports the required join,
a contradiction.
\end{proof}

Take $K_n=1$ and $G_n\ge|D_n|$. For $i=n,\ldots,2$ choose $K_{i-1}$
by Lemma~\ref{lem:width}, then $G_{i-1}\ge|D_{i-1}|$. The uniformity in
all remaining completions keeps the earlier choices valid.

\subsection{Capturing group values by regular traces}
Include justifications for all the generators from
Section~\ref{sub:profiles}. The zero vector gives atoms. Otherwise let
$i$ be the least index with positive grade. For an old generator attach
full lower profiles at the same word with grades $G_j$ for $j<i$ to
its old $i$-color. Equation~\eqref{eq:full} gives a true row at a
strictly earlier vector, even if some lower grades increase in going
backwards. Promote it to the desired generator, weakening permissions
as necessary. For an enlargement use the old row and insertion just
proved, again allowing decreases. There are only finitely many distinct
justifications, since the colors, rows, atoms, indices and possible
middle languages from grid downsets are finite.

\begin{lemma}\label{lem:trace}
With all these tags in the trace automata, for every true pair $(u,r)$,
\begin{equation}\label{eq:trace}
 \gamma(u)\in\gamma(\overline{V_r}).
\end{equation}
\end{lemma}
\begin{proof}
Induct lexicographically on the vector. For each generator, its group
value can be approximated by images of words of its own tag. Atoms
are exact, promotions use the induction hypothesis, and enlargements
use $\gamma(p)=1$. This reasoning uses only the tag definitions.

For a finite product of generators all prefix product rows are true and
\eqref{eq:grammar} supplies \eqref{eq:edge}. Decreases can be made at
the last transition, or at the generator itself for a single factor,
since the family includes decreases. Concatenate approximating words
from the specified tags along these transitions. Their images approach
the product value. For limits keep the finite row constant along a
subsequence and use continuity of $\gamma$ and closedness of the trace
image.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
If $r\in\mathcal N_{\rm sem}$, apply \eqref{eq:trace} at a witness
$u$ with $\gamma(u)=1$. Equation~\eqref{eq:kernel} gives $\N(V_r)$.
Thus $\mathcal N_{\rm sem}\subseteq\mathcal N_{\rm tr}$. Every
side condition keeps its witnesses when the allowed output set grows,
so this inclusion alone suffices. For pointlike $S$ take a representative
$u$ of its common class. The one-vertex template marked by $S$ belongs
to $\Pi_n(u)$. Starting with $\mu(u)$ attach full profiles down to
index one using \eqref{eq:full}. The resulting row permits every path
over $S$, since the path can stay at that single vertex. Its trace
is nonempty by \eqref{eq:trace}.

Enumerate finite grammars, rows and justifications by total encoding
length, rejecting malformed candidates. Every check terminates by
Lemma~\ref{lem:finite}. Interleave this enumeration with the finite-test
search of Section~\ref{sec:comparison}. Proposition~\ref{prop:sound}
and the construction above give success of exactly one search for each
nonempty set of labels. Lemma~\ref{lem:chain} finishes the decision.
The algorithm never has to compute a compact representative, the
quotient in Section~\ref{sec:bound} or the widths just chosen. We make
no elementary complexity claim.
\end{proof}

\subsection{Adjoining a finite quotient to the basis}\label{sub:finitefactor}

The same algorithm works with one further piece of input, a morphism
$\delta:A^*\to T$ to an arbitrary finite monoid, given by its table
and the images of the letters. More precisely, all three decisions in
Theorem~\ref{thm:main} hold with starting algebra
\[
 C=\Bool\bigl(\G\cup\{\delta^{-1}(t):t\in T\}\bigr)
\]
and with the original oracle for $\G$. This includes every explicitly
given finite quotient-closed Boolean algebra by taking $\G$ trivial
and using the product of the syntactic morphisms of its generators.
The use of a finite coordinate alongside the group tests goes back to
the half-level argument of \cite{Li}. We give the changes for Boolean
levels because an idempotent of $T$ need not be its identity.

Include $\delta$ in $\mu$ and write $\delta(m)$ for the corresponding
projection of a label. Enumerating the recovered group coordinates
together with $\delta$ enumerates the base tests. In the compact space,
comparison at zero now means equality of \emph{both} $\gamma$ and
$\delta$. The cut and power proofs in Lemma~\ref{lem:cuts} use only
the quotient-closed Boolean algebra at zero. At index one, the
successors of $\eps$ have values $(1,1_T)$, and the successors of $a$
are $xay$ with these values on each flank. Indeed the marked cut
forces both flank comparisons with $\eps$, and the converse follows
by multiplication. The singleton assertions at higher indices persist.

Let $U_t$ consist of the stripped requests from neutral rows with
$\delta(m_r)=t$. These are regular languages obtained by restricting
the starting states. Make just two changes to the table tests.
\begin{itemize}
\item For atoms use $U_{1_T}$ in place of $U$, on both flanks for a
letter.
\item For insertion at one from $s$, require
$Z\subseteq U_{\delta(m_s)}$.
\end{itemize}
Thus the old root and each middle root agree at zero, as required
by \eqref{eq:power}. At larger indices the retained comparison itself
forces agreement at zero. This proves soundness with the same descent.
In particular the tag of an insertion is still $\eps$. A tag tracks
only $\gamma$, while the label tracks $\delta$.

For completeness, Sections~\ref{sec:enlarge}--\ref{sec:transfer} use
the positive comparisons through closedness, compatibility, cuts and
the preceding-level agreement. All these properties still hold.
In Section~\ref{sec:complete} the templates above $\eps$ now give
representatives of finite value $1_T$, also after each marked cut.
At an insertion at one the representative $v$ in
\eqref{eq:restore} satisfies $p\le_1 v$, hence
$\delta(v)=\delta(p)=\delta(m_s)$. This proves the two strengthened
tests with semantic witnesses. The higher join and the choice of
widths are unchanged. Since $\gamma(p)=1$ for every idempotent $p$,
Lemma~\ref{lem:trace} still gives the required neutral rows, with
their finite values already fixed by their labels.

For instance, let $T$ record whether a word is empty. A nonempty
idempotent has the absorbing value, so a rule requiring the identity
of $T$ at every insertion would lose this case. The resulting basis
is $\Bool(\G\cup\{\{\eps\}\})$. One may even adjoin all finite
languages instead without changing any positive level. The first
polynomial closure already contains singletons and length thresholds,
hence all cofinite sets. It is a lattice, so it contains every finite
modification of a basis language. Now use idempotence of $\Pol$,
as in the dot-depth case of \cite[Section~1]{PengWu}.

\paragraph{Half levels and the exact role of the oracle.}
For either starting algebra the same tables decide covering at $P_n$
for every $n\ge1$. We spell out the connection with the star test of
\cite{Li}. Failure of covering is equivalent to the existence of
$x\in\overline K$ and $y_i\in\overline{L_i}$ with $x\le_n y_i$ for
every $i$. Such a star defeats any cover. Conversely, if no star
exists, for each $x$ some obstacle contains no successor. Compactness
of that obstacle gives a finite intersection of positive tests true
at $x$ that misses it. A finite subcover of $\overline K$ finishes
the argument. For an empty list of obstacles the star requires only
$x\in\overline K$.

Enumerate positive covers on one side. On the other side replace the
path query by a row of nonempty trace with root label in the accepting
set for $K$ and a permitted one-vertex $n$-branch for an accepting
label of each $L_i$. Soundness serves these children together.
Conversely, at a star center the full profile $\Pi_n(x)$ contains a
singleton template for each requested child. Attaching full profiles
as above gives the row even with top width $K_n=1$. This recovers half-level
covering under the neutral-test hypothesis. In the pure group case
the hypothesis is also necessary for a procedure covering \emph{all}
positive half levels. At $P_1$, failure to separate $\{\eps\}$ from
$V$ is exactly $\N(V)$, since a marked product containing $\eps$ has
no markers.

\paragraph{Why the converse changes at integer levels.}
Over a fixed unary alphabet, even a program for covering at
\emph{all} positive integer levels does not uniformly supply $\N$.
This holds even when the basis is promised finite but no presentation
of it is supplied. To see this,
write $\G_q$ for the algebra of length tests modulo $q$, with
$q=1$ giving the trivial basis. At every positive integer level
$B_n(\G_q)$ consists exactly of the ultimately $q$-periodic languages.
Indeed finite unions of single lengths and arithmetic progressions
of step $q$ are closed under Boolean operations and marked products,
and length thresholds together with the basis suffice at level one.

For an input list $K,L_1,\ldots,L_d$ the covering test has two parts.
First, no word may belong to all $d+1$ input languages. Second, no residue
modulo $q$ may contain infinitely many words of \emph{each} language.
Both conditions are necessary since finitely many cover pieces
stabilize on a common tail of every residue. They suffice by covering
each residue with infinitely many words of $K$ above a common
threshold, then covering the remaining words of $K$ individually.
If $q$ is coprime to the eventual periods of all input languages,
every infinite one meets every residue infinitely often. The answer
then coincides with the answer at $q=1$.

Given a machine, take $q=1$ if it never halts, and otherwise the
first prime greater than its halting time. We can produce a total
covering program uniformly. On each input compute positive eventual
periods by determinization and simulate the machine through their
maximum. On observing a halt use the prescribed prime. Otherwise
answer for $q=1$, which remains correct after any later halt.
But $\N(\{a\})$ holds exactly when $q=1$. Recovering the neutral test
even from the code of this program would decide nonhalting. This
separates the two uniform inputs. Each individual $\G_q$ has a
decidable neutral test.

\section{Deciding the neutral-element predicate}\label{sec:groups}

\subsection{Finite coordinates and length tests}
For a finite list of morphisms use their product. Product-automaton
reachability tests whether an accepting word maps to $1$. This handles
a given finite group with all assignments of the letters and a finite
group-language algebra supplied by generating tests, after adjoining
their quotients and taking syntactic morphisms.

For the basis $\mathrm{MOD}$ of length tests, project an automaton onto
length, determinize and follow its unary orbit. Let $b$ be a preperiod
and $d>0$ a period. The predicate holds exactly when length zero occurs
or the periodic tail contains residue zero modulo $d$. In the latter
case arbitrarily large multiples of any prescribed modulus occur, by
taking multiples of its least common multiple with $d$. Otherwise a
multiple of $d$ larger than $b$ excludes all witnesses.

\subsection{Components of an automaton}
For a pseudovariety $\HH$ of finite groups (a nonempty class closed
under subgroups, quotients and finite products), write $\G_{\HH}$ for
the basis allowing all morphisms into its groups. In the free group
$F(A)$ use the pro-$\HH$ topology, with basic neighborhoods the fibers
of morphisms into groups in $\HH$. Each positive morphism extends to
$F(A)$, so the predicate means $1\in\cl_{\HH}(V)$, where closures are
taken in the free group.

\begin{lemma}\label{lem:scc}
From an automaton for $V$ one can compute a finite union of products
$H_1\cdots H_k b$ of finitely generated subgroups of $F(A)$ followed
by a fixed group word, having the same image as $V$ in every finite group.
\end{lemma}
\begin{proof}
Remove empty transitions. Fix an itinerary of strongly connected
components of an accepting run, including the entry and exit vertices
and intervening edges. There are finitely many choices. In a component
with entry $o$, choose paths $t_x:o\to x$ and $r_x:x\to o$ with
$t_o=\eps$. In any finite group the images of loops at $o$ form a
subgroup generated by the images of
\[
 t_x a t_y^{-1}\qquad (x\xrightarrow{a}y\text{ internal}).
\]
Indeed each of these is the image of the loop $t_x a r_y$ times the
inverse of the image of the loop $t_y r_y$. The reverse inclusion follows
by telescoping. Images of paths to an exit $z$ form exactly this subgroup
times the image of $t_z$, by appending $r_z$ for one direction and
prepending loops for the other. Move constants to the right using
conjugation, then take the union over itineraries.
\end{proof}

\paragraph{All finite abelian groups.}
Pass to the abelianization $\mathbb Z^A$. Each product in
Lemma~\ref{lem:scc} becomes a coset $b+\Lambda$, where $\Lambda$ is
generated by the exponent-sum vectors of all its subgroup generators.
Test $-b\in\Lambda$ by Smith normal form. If this holds for one coset,
every finite abelian image contains zero. Otherwise each nonzero class
of $b$ in the finitely generated abelian group $\mathbb Z^A/\Lambda$
survives in some finite quotient, by the same normal form. The product
of these finitely many quotients excludes zero on the entire union.
This proves decidability without assuming extension closure of the
abelian class.

\subsection{Extension-closed classes}
Assume $\HH$ is a nontrivial pseudovariety of finite groups closed
under extensions. Under this hypothesis the product theorem for free
groups \cite{RZ93,RZ94,AS} says that a finite product of finitely
generated pro-$\HH$-closed subgroups is pro-$\HH$-closed. Suppose
we can compute finite bases for $C_i=\cl_{\HH}(H_i)$. We apply the
theorem to these closed factors, obtaining
\begin{equation}\label{eq:closedprod}
 \cl_{\HH}(H_1\cdots H_k b)=C_1\cdots C_k b .
\end{equation}
Continuity of multiplication gives inclusion from right to left,
and closedness gives the converse. Having the same images in finite
quotients implies having the same closure, and closure commutes with
finite unions.

For each $i$ let $S_i$ be a finite set of words generating $C_i$ as
a subgroup. To test identity membership on the right, use an automaton for
\[
 (S_1\cup S_1^{-1})^*\cdots(S_k\cup S_k^{-1})^*b .
\]
Each star allows arbitrary interleavings of the generators of one
subgroup and their inverses. Include empty loops at every vertex and
saturate the empty edges
under composition and under cancellation of a letter and its inverse
around an empty path. Each added edge represents a word freely reducing
to the identity. Conversely any word reducing to the identity decomposes
into nested inverse pairs and concatenations, by matching the first
letter's cancellation and inducting. Empty reachability is thus exact.

For all finite groups $\mathbf G$, finitely generated subgroups of a
free group are closed in the profinite topology \cite{RZ93}. One can
also use the Type~II theorem of Ash \cite{Ash} or apply the separation
algorithm of Place and Zeitoun \cite{PZ23} to $\{\eps\},V$. For the
class $\mathbf G_p$ of finite $p$-groups, effective subgroup closure
is classical \cite{RZ94,MSW}. Section~\ref{sub:density} gives the
finite computation explicitly, uniformly in the prime $p$.

\begin{corollary}\label{cor:bases}
Covering, separation and membership at the positive integer levels are uniformly
decidable for every basis with decidable $\N$. These include explicit
finite group bases, $\mathrm{MOD}$ and the bases of all finite groups,
all finite $p$-groups and all finite abelian groups.
\end{corollary}

\paragraph{The relative Type II kernel.}
For an onto morphism $\nu:A^*\to M$, the relative kernel consists of
those $m$ related to $1$ by every relational morphism to a group in
$\HH$, that is, a submonoid of the direct product with full first
projection. This is precisely $\N(\nu^{-1}(m))$ for $\G_{\HH}$.
Every group morphism $\eta$ gives the relation
$\{(\nu(w),\eta(w)):w\in A^*\}$. Conversely choose in any such relation
an image for each letter, obtaining a word morphism whose joint image
lies inside the relation. For a union of fibers the predicate holds
exactly when it holds on some fiber, since a finite product combines
the counterexamples otherwise. This equivalence uses all assignments
of the letters. For $\mathrm{MOD}$ a single canonical length map
suffices at each modulus. Distinct letters must have the same image
in every coordinate, though this common image need not be the
standard generator.

\section{The solvable-group obstruction}\label{sec:sol}

We prove Theorem~\ref{thm:sol}. All arrows transform procedures.
In particular, (5) requires an output list of generators, and a
reduction may make several calls to its input procedure. The implications
$(1)\Rightarrow(2)\Rightarrow(3)$ follow by using the complement as
sole obstacle and then restricting inputs. The step from loop languages
to extension, $(3)\Rightarrow(4)$, follows from the level-one
characterization of Place and Zeitoun \cite{PZ22}. We give both a
direct proof by annotated subwords and the short deduction from their
identity below.

For extension-closed group pseudovarieties, Margolis, Sapir and Weil
\cite{MSW} established the equivalence of extension and subgroup
closure, (4) and (5). The equivalence of (5) and (6) is
\cite[Proposition~2.8]{MST}. We give the graph constructions to show
how these procedures supply the regular-language test (7) via
Section~\ref{sec:groups}. The step that reaches every positive integer
level is $(7)\Rightarrow(1)$, by Theorem~\ref{thm:main}.

\subsection{Loop languages at level one}
Given partial injections, draw an edge labeled $a$ for each defined
value of the injection named $a$, with its reverse labeled $\bar a$.
In the language problem $a,\bar a$ are \emph{independent letters}.
Work in one connected component at a time. Component extensions combine
by disjoint union since the resulting group embeds in the product of
the component groups. Conversely any global extension restricts the embedding to
each component, with the same ambient action. An empty set presents no constraint.

\begin{proposition}\label{prop:loop}
For any pseudovariety $\HH$ of finite groups, let $\Gamma$ be a finite
connected inverse graph and $L$ the language of defined paths from a
chosen vertex $o$ to itself. Then
\[
 L\in B_1(\G_{\HH})\quad\Longleftrightarrow\quad
 \Gamma\text{ embeds in a finite permutation action in }\HH .
\]
\end{proposition}
\begin{proof}
In an embedding assign reverse letters the inverse permutations. Track
the image of $o$ under each prefix. Forbid each occurrence of a letter
for which the current vertex has no such graph edge. Each violation is
a one-marker product with a group condition on its prefix and arbitrary
suffix. Require also that the final action fix $o$. Induction on prefixes
shows that these tests recognize $L$.

Conversely take a finite Boolean expression for $L$ with joint group
morphism $\eta$ and at most $k$ markers per product. Annotate the
occurrence of $a$ in $xay$ by $(\eta(x),a)$. The total image and the
scattered subwords of length at most $k$ in this annotated sequence
determine the expression. Indeed for selected markers with prefix
values $g_i$ the gaps have images
\[
 g_1,\quad (g_i\eta(a_i))^{-1}g_{i+1}\ (1\le i<s),\quad
 (g_s\eta(a_s))^{-1}\eta(x_{\rm tot}),
\]
where $x_{\rm tot}$ denotes the full word. With no markers only the
total image is needed.

The set $J=\eta(L)$ is a subgroup since it is a submonoid of a finite
group. Paths from $o$ to a vertex $q$ have images in a single right
coset $J\eta(u_q)$ by appending a common return path. They attain the
entire coset by prepending loops. Suppose distinct vertices $q,r$ have
the same coset. Take paths $u,v$ to them with $\eta(u)=\eta(v)$ and
a return $z$ from $r$ to $o$. Then $uz\notin L$ since $z$ acts by a
partial injection. Yet $\eta(uz)=\eta(vz)\in J$, so some loop $t$ has
$\eta(uzt)=1$. Appending this loop cannot repair the failure, since
it fixes $o$ and is injective wherever defined.

Let $D$ be the set of annotations occurring on loops at $o$. All
annotations of $uzt$ belong to $D$. Those in $u$ occur in a loop
completing $u$, and the rest agree with the corresponding suffix of
$vzt$. Build a loop $s$ of image $1$ containing every member of $D$
as an annotation. For each member append a correcting loop of inverse
image to a witnessing loop, then concatenate the corrected loops.
Use $s=\eps$ if $D$ is empty. The words
\[
 s^{k+1}\qquad\text{and}\qquad s^{k+1}uzt
\]
have equal total image and the same annotated scattered subwords
through length $k$. Their common prefix supplies all sequences in
$D^{\le k}$ and the suffix adds no new symbol. Only the first is a loop,
contradicting the expression.

Hence the cosets distinguish vertices. Right multiplication by
$\eta(a)$ on $J\backslash\eta(A^*)$ realizes the forward edges and the
resulting permutation group belongs to $\HH$. The inverse permutations
then realize the reverse edges. We imposed no equality between
$\eta(\bar a)$ and $\eta(a)^{-1}$ in proving injectivity.
\end{proof}

A failure sink completes the automaton for $L$. Taking $\HH$ to be all
finite solvable groups proves $(3)\Rightarrow(4)$.

\paragraph{Deduction from the level-one identity.}
For the converse in Proposition~\ref{prop:loop}, suppose
$L\in B_1(\G_{\HH})$ and let $\alpha$ be its syntactic morphism on
the signed alphabet. Each fiber of $\alpha$ belongs to $B_1(\G_{\HH})$
by quotient and Boolean closure. Call $(q,s)$ a $\G_{\HH}$-pair if
no basis language separates $\alpha^{-1}(q)$ from $\alpha^{-1}(s)$.
Take the product $\beta$ of coordinates recognizing one separator
for each nonpair. Equal $\beta$-images imply a $\G_{\HH}$-pair of
$\alpha$-images, as in \cite[Lemma~10]{PZ22}. Place and Zeitoun
\cite[Theorem~16, equation~(4)]{PZ22} show that all the fibers belong
to $B_1(\G_{\HH})$ if and only if every $\G_{\HH}$-pair $(q,s)$ and
all $r,t$ in the syntactic monoid satisfy
\[
 (qr)^\omega(st)^{\omega+1}=(qr)^\omega q t(st)^\omega .
\]
See also \cite[Theorem~10.10]{PZ26}.

Suppose paths $u,v$ from $o$ to distinct vertices satisfy
$\beta(u)=\beta(v)$. Write $u',v'$ for their graph reverses and take
$(q,r,s,t)=(\alpha(u),\alpha(u'),\alpha(v),\alpha(v'))$.
At a common positive idempotent exponent the left side represents a
product of loops. On the right, after the initial loops, $uv'$ is
undefined or ends away from $o$, since $v'$ is injective and returns
the endpoint of $v$ to $o$. Further copies of $vv'$ cannot repair
this failure. This contradicts equality of the syntactic images.
The coset construction in the proof now applies to $\beta$. The graph
reverses need not map to group inverses under $\beta$.

\paragraph{The inverse-monoid interpretation.}
Steinberg \cite{Steinberg} identified the monoid pseudovariety of the
variety generated by polynomial closure of the $\HH$-languages as
$\mathbf J*\HH$, where $\mathbf J$ denotes the $\mathcal J$-trivial
monoids. Auinger and Steinberg \cite[Sections~3--4]{AS03} relate
extension to membership of the transition inverse monoid in
$\mathbf{Sl}*\HH$, where $\mathbf{Sl}$ denotes the semilattices.
Here the transition monoid of partial maps is the syntactic monoid
of $L$. Every vertex is reachable, and a return path from it
distinguishes it from every other vertex and from the failure sink,
if reachable. Completing partial maps by that sink preserves equality
of transformations. Thus on these inverse monoids the two tests
agree. This also follows from the discussion before
\cite[Theorem~4.1]{AS03} by sandwiching $\mathbf J*\HH$ between
$\mathbf{Sl}*\HH$ and $\mathbf{DA}*\HH$. Proposition~\ref{prop:loop}
gives a language proof.

\subsection{Computing closure from extension}\label{sub:closure}
We prove $(4)\Rightarrow(5)$ for any nontrivial extension-closed
$\HH$. Such a class contains a cyclic group of some prime order $p$
by subgroup closure, hence all finite $p$-groups by extension closure.
Let $F=F(A)$ and $H=\langle h_1,\ldots,h_m\rangle\le F$.

Make a bouquet of loops spelling the signed words $h_i$ at $o$.
Include reverse edges and fold edges with equal source and label,
identifying their targets and reverse edges. This terminates and
preserves the subgroup of loop labels in $F$. A path crossing an
identification lifts after inserting the inverse of one folded edge
followed by the other, of trivial group label. In the resulting
deterministic inverse graph $\Gamma$ adjacent inverse letters must
traverse an edge and its reverse. Reduced loops therefore inject into
$F$. A spanning tree gives a basis by taking the tree paths to and from
each non-tree edge, once per inverse pair.

Every morphism $\eta:F\to G$ with $G\in\HH$ gives a graph map into the
action on $\eta(H)\backslash G$ by sending the endpoint of $u$ to
$\eta(H)\eta(u)$. This is well-defined since paths to the same vertex
differ by a loop. Conversely a graph map into such a group action factors
through the corresponding coset map to the orbit of the base vertex,
since $\eta(H)$ fixes that vertex.

Enumerate all partitions of the vertex set, discarding those whose
quotient is not a deterministic inverse graph. Test extension of the
partial injections of each quotient by (4). The passing partitions are
exactly the kernels of graph maps into finite $\HH$ actions. Intersect
them. This intersection is realized by a finite product, and the
one-vertex quotient always passes. Write $\Delta$ for the resulting
embedded graph and $C$ for its loop subgroup. Then
\[
 H\le C\le\cl_{\HH}(H),
\]
since every coset map factors through $\Delta$, taking any loop there
into $\eta(H)$.

To prove closedness, take an embedding and let $U\le F$ be the
stabilizer of its base vertex. It is clopen of finite index. The
Schreier graph on the orbit contains $\Delta$ as a subgraph. Extend a
spanning tree of $\Delta$ to one of the orbit graph. The corresponding
bases show that $C$ is a free factor of $U$.

The topology induced on $U$ is its full pro-$\HH$ topology. Indeed,
if $N\triangleleft U$ with $U/N\in\HH$, take an open normal
$U_0\triangleleft F$ inside $U$ from the action kernel. The core
$N_0=\bigcap_{f\in F}fNf^{-1}$ is an intersection of finitely many
conjugates. Since $U_0$ lies in every conjugate of $U$,
$U_0/(U_0\cap N_0)$ embeds in a product of conjugates of $U/N$.
Hence $F/(U_0\cap N_0)\in\HH$ by extension closure. This gives the
required induced neighborhood. The other inclusion follows by
restriction.

For clarity, the topology is Hausdorff because finite-rank free groups
are residually finite $p$. Map generators to $1+X_i$ in noncommutative
power series over $\mathbb F_p$. For a nontrivial reduced syllable word
with successive distinct variables and nonzero exponents $e_j$, select
degree $p^{v_p(e_j)}$ in each successive syllable. Its coefficient is
$e_j/p^{v_p(e_j)}$ modulo $p$ by the characteristic-$p$ power identity,
also for negative exponents. The resulting monomial has nonzero
coefficient, since omitting any syllable would give fewer runs of
variables. Truncation above the total degree gives a finite group
$1+I$ of $p$-power order for the truncated augmentation ideal $I$ and
separates the word.

The retraction of $U$ killing the complementary free generators is
continuous. Its fixed set $C$ is closed in $U$, hence in $F$. We obtain
$C=\cl_{\HH}(H)$ and can output its spanning-tree basis. This
construction used only the answers on the finitely many quotient
graphs. The embedding and the prime used to prove closedness need
never be found.

\subsection{Density and the regular kernel}\label{sub:density}
Problem (5) decides (6) by testing whether every free generator lies
in the output subgroup, using the folded graph. Conversely enumerate
the deterministic inverse quotient graphs of $\Gamma$ and their loop
subgroups $K$. One of them gives the actual closure $C$ by the existence
argument of Section~\ref{sub:closure}, independently of any decision
procedure. Express the generators of $H$ in the spanning-tree basis of
each $K$ and use (6) to test intrinsic density in $K$. The rank of
$K$ can differ from the ambient rank, which is why the density
procedure must be uniform in rank. Density implies
$K\subseteq\cl_{\HH}(H)$ by restricting morphisms of $F$. Conversely
$C$ passes because its induced topology is full by the open-subgroup
argument and the continuous retraction $U\to C$. Thus the greatest
passing subgroup is the closure. Inclusion of finitely generated
subgroups is tested generator by generator. This proves $(6)\Rightarrow(5)$.

For $\mathbf G_p$, density means that the generators span the
abelianization modulo $p$. Failure gives a surjection onto $C_p$
that kills the subgroup. Conversely any proper image in a finite
$p$-group lies in a maximal subgroup, normal of index $p$. For the
last fact take a central subgroup of order $p$. If it lies in the
maximal subgroup, use induction in the quotient. Otherwise the two
generate the whole group, and centrality gives normality and index
$p$. This supplies the uniform rank test used for $\mathbf G_p$ in
Section~\ref{sec:groups}. The argument depends on the maximal-subgroup
property of finite $p$-groups. It supplies no such test for density
with respect to all finite solvable groups.

For the extension-closed class of all finite solvable groups,
Lemma~\ref{lem:scc}, \eqref{eq:closedprod} and free cancellation prove
$(5)\Rightarrow(7)$. Theorem~\ref{thm:main} proves $(7)\Rightarrow(1)$,
completing the proof of Theorem~\ref{thm:sol}. In fact the same
equivalences hold for every nontrivial extension-closed pseudovariety
$\HH$. No independent enumeration of its finite groups is required.
Even (3) recovers membership of finite groups in $\HH$ by applying
Proposition~\ref{prop:loop} to a complete signed Cayley graph. The
extending group preserves the original vertices and restricts onto
the given regular group. Conversely that group acts if it belongs to
$\HH$.

There is also a direct reduction from (7) to (4). Test the regular
language of paths between two distinct vertices, over the independent
signed letters. If a morphism avoids the identity there, the coset map
based at the first vertex separates the two vertices. Conversely any
action separating them assigns inverse permutations to inverse letters,
and every such path moves the first vertex. Finite products combine
all the pair tests.

\subsection{Two letters suffice for the solvable obstruction}\label{sub:binary}

The dependence on the alphabet in Theorem~\ref{thm:sol} can be
reduced further. Each of the following procedures alone would decide
all seven problems.
\begin{itemize}
\item Decide $B_1(\sol)$ membership on binary loop languages of
strongly connected directed graphs in which one letter is a permutation
and the other a partial injection.
\item Decide the solvable neutral predicate on binary path languages
between distinct vertices of such graphs.
\item Compute prosolvable closure generators in the free group of rank two.
\end{itemize}
The converse implications are restrictions of (2), (7) and (5).
The two letters in the first two assertions are ordinary input
letters. They do not form a letter and its formal inverse.

First, the loop criterion of Proposition~\ref{prop:loop} holds for any
strongly connected directed graph of partial injections. In the
forward construction from an action, simply use its assigned
permutations. In the other direction the annotated-subword proof uses
return paths, injectivity and closure of loops under concatenation.
Strong connectivity supplies all the return paths, and right
multiplication on cosets now realizes every directed edge as given.
Likewise for vertices $x\ne y$, a morphism avoiding $1$ on all paths
from $x$ to $y$ gives a graph map into an action separating them.
Indeed the image of those paths is a full right coset of the loop
image at $x$, so this coset differs from that at $x$. Conversely
such an action avoids $1$ on those paths. Taking products over pairs
gives an embedding. This proves that either language test decides
extension for the indicated binary graphs.

For (4) we adapt the layered encoding of Etedadialiabadi and Gao
\cite[Theorem~3.13, Definition~4.7 and Theorems~4.8--4.9]{EG}.
They use a cyclic shift and prove an instance equivalence for
extensions to groups with prescribed prime divisors. Here we need
solvability and strong connectivity for the two language tests.
Work in one connected component $X$ of the undirected edge graph.
List the partial injections and their partial inverses as
$f_0,\ldots,f_{d-1}$, where $d$ is twice the number of input maps.
An empty list always extends. On $X\times\mathbb Z/d\mathbb Z$ use
the two letters
\[
 (x,j)a=(x,j+1),\qquad (x,j)b=(f_j(x),j)
       \quad\text{when }f_j(x)\text{ is defined}.
\]
Here $a$ is defined everywhere. The directed graph is strongly connected since
one can shift to the required layer for either orientation of each
edge, then shift to any desired final layer.

If the original maps on this component extend on $Y$ with solvable
group $G$, use their
extensions and the corresponding inverses on the layers of
$Y\times\mathbb Z/d\mathbb Z$. The generated group lies in
$G^d\rtimes C_d$, with the cyclic group permuting the factors, and is
solvable. Conversely, for any solvable extension of the two letters,
the permutations $a^j b a^{-j}$ extend $f_j$ on the copy $X\times\{0\}$
under our right-action convention. They generate a subgroup of the
extending group. This direction needs no assumption on the order of
$a$ outside the prescribed vertices. The construction uses $d|X|$
vertices before adding a possible failure sink.

For the rank assertion, take $r\ge1$ and map $F(a,b)$ onto $C_r$ by
sending $a$ to a generator and $b$ to $1$. The kernel is open and has
Schreier basis
\[
 a^r,\qquad a^j b a^{-j}\quad(0\le j<r).
\]
Indeed the $a$-edges form a cycle with a $b$-loop at each vertex.
The last $r$ generators span a free factor $D$ of the kernel.
By the induced-topology and retraction arguments of
Section~\ref{sub:closure}, $D$ is closed and carries its full
prosolvable topology. Embed the input free group as $D$, compute the
ambient closure and rewrite its generators in this basis. They lie
in $D$, so free reduction removes the complementary generator.
Rank zero is trivial. This argument concerns closure. Testing density
in the ambient rank-two group would fail for every subgroup of a
proper closed $D$.

The same three restrictions suffice for any nontrivial
extension-closed $\HH$. Choose a prime $p$ with $C_p\in\HH$.
For the binary graph take the number of layers to be a power of $p$
at least $d$, leaving $b$ undefined on surplus layers and using
identities there in the extension. For the rank reduction take a
cycle of $p$-power length at least $r$ and use just the first $r$
conjugates as a free factor. Extension closure supplies the required
cyclic groups and the wreath products.

The prime need not be supplied. For each prime $q$ try a directed
$q$-cycle for $a$ with $b$ nowhere defined. Extension is possible
exactly when $C_q\in\HH$, since the order of any extending permutation
is divisible by $q$. Either binary test decides extension on this
graph. With a rank-two closure procedure, test instead whether
$a\notin\cl_{\HH}(\langle a^q\rangle)$ in $F(a,b)$. This too is
equivalent to $C_q\in\HH$. If $C_q$ is absent, every allowed image
of $a$ has order coprime to $q$ and is generated by its $q$th power.
If present, map $a$ to a generator of $C_q$ and $b$ to $1$.
The search succeeds by Cauchy's theorem and nontriviality.

For all finite solvable groups, the unary case has no such
obstruction. Every partial injection
extends by closing its chains into cycles. In rank one every subgroup
is closed, and the neutral predicate is the length test of
Section~\ref{sec:groups}. Every unary regular language is ultimately
periodic and belongs to $B_1(\sol)$ by combining length thresholds
with cyclic congruences. Thus two letters already capture the full
decision problem, while one letter admits direct algorithms.

\begin{example}\label{ex:a5}
For a positive onto morphism $\nu:A^*\to A_5$, every fiber passes
the solvable predicate. In fact the joint image of $\nu$ and any
solvable group map is a finite subgroup projecting onto $A_5$.
Its iterated derived subgroup eventually has trivial second projection
and still projects onto $A_5$ in the first coordinate, since $A_5$ is
perfect. For the full group basis only the identity fiber passes, by
taking $\eta=\nu$.
\end{example}

Almeida \cite[Section~5]{Almeida} records the open kernel problem for
all finite solvable groups. The extension problem for this class
remains unresolved here. The density theorem for supersolvable groups
\cite{MSTsu} concerns a smaller class. Example~\ref{ex:a5} explains
why the full-group kernel cannot be substituted for the solvable one.

\subsection{Nilpotent groups with prescribed primes}\label{sub:nil}

The density computation in Section~\ref{sub:density} also gives a
precise intermediate case. Let $S$ be a nonempty set of primes and
let $\HH_S$ consist of the finite nilpotent groups whose orders have
all their prime divisors in $S$. For $\G_{\HH_S}$ the following
procedures compute one another uniformly:
\begin{itemize}
\item testing membership of a prime in $S$,
\item deciding $\N$ on regular languages,
\item deciding covering at all positive integer levels,
\item deciding membership at level one on a unary alphabet.
\end{itemize}
For the set of all primes, computability of the nilpotent kernel
is due to Almeida, Shahzamanian and Steinberg
\cite[Proposition~2.2, Corollary~2.8 and Theorem~3.2]{ASS}.
We explain why a membership test for $S$ suffices even when we
cannot decide whether $S$ is finite.

Use Lemma~\ref{lem:scc}. One and the same product $H_1\cdots H_k b$
in that finite union must hit the identity in every allowed quotient.
Otherwise a finite direct product combines the obstructions. For a
fixed product, it suffices to test every $p\in S$ separately in the
pro-$p$ topology. Indeed a finite nilpotent group is the direct
product of its Sylow subgroups. Every subgroup of this product splits
as the product of its projections, since powers isolate each component
by the Chinese remainder theorem. Thus the choices in the different
Sylow factors can be combined separately for each $H_i$. The order of
these tests matters. The language $a(aa)^*\cup b(bbb)^*$ passes every
single-prime test, yet fails in $C_2\times C_3$ when $a,b$ generate
the respective factors.

For each $H_i$ enumerate the finite list of candidate overgroups
from Section~\ref{sub:density}. For a candidate of rank $r$ write the
generators of $H_i$ in its free basis and form the matrix of exponent
sums. The candidate passes at $p$ precisely when this matrix has rank
$r$ modulo $p$. Discard candidates of smaller rational rank. For
each remaining candidate of positive rank take the prime divisors
of one nonzero minor of order $r$, and let $E$ be their finite union
over all candidates and factors. Rank zero gives no exceptions.
Outside $E$ the passing lists are constant. At an exceptional prime
they can only shrink. The greatest passing subgroup for each factor
at any prime is therefore contained in its value at a prime outside
$E$.

Test the closed product in \eqref{eq:closedprod} at one prime outside
$E$, whether or not that prime belongs to $S$. Failure rules out the
product for every prime, so nonemptiness of $S$ rules it out for
$\HH_S$. On success it remains to test only the primes of $E\cap S$.
This gives the neutral test, and Theorem~\ref{thm:main} gives covering
and hence unary membership at level one.

Conversely, for each prime $q$ the unary language $(a^q)^*$ belongs
to $B_1(\G_{\HH_S})$ exactly when $q\in S$. In fact this holds at
every positive integer level. If $q\in S$ use the cyclic group of
order $q$. Otherwise every finite expression uses some common period
$d$ coprime to $q$ for all its basis tests. Ultimate periodicity with
period $d$ is preserved by Boolean operations and by marked products.
For the latter, write each length set as a finite union of singletons
and progressions of step $d$ and add lengths. The multiples of $q$
cannot have such a period.

In fact unary membership at any positive integer level still reduces
to prime membership when $S$ may be empty. Compute the least eventual
period from the unary orbit. It divides every eventual period, so all
its prime divisors must lie in $S$. Conversely, under that condition
the period is available as a cyclic test. Length thresholds at level
one handle the finite prefix.

To compute $\N$ or covering over arbitrary alphabets uniformly from
prime membership, one extra bit distinguishing $S=\varnothing$ is
necessary and sufficient if empty sets are allowed. The empty set
gives the trivial basis. Conversely $\N(\{a\})$ holds exactly in this
case, and binary $B_1$ membership of $(ab)^*$ detects nonemptiness by
the argument in the next section, which works also modulo two.
No procedure making finitely many prime queries on the empty set can
distinguish it from every singleton.

\section{Why membership in the basis does not suffice}\label{sec:weak}

Auinger and Steinberg \cite{AS03} constructed proper pseudovarieties
of solvable groups with decidable group membership and undecidable
extension of partial permutations. Their Theorem~4.1 also gives
undecidable membership for $\mathbf J*\mathbf U$ for the class
$\mathbf U$ constructed there. For their full language bases,
membership is decidable by testing the syntactic monoid, while
Proposition~\ref{prop:loop} gives undecidability at level one.
This phenomenon for specially chosen classes leaves the case of all
finite solvable groups open.

We isolate two further distinctions. In the first construction the
input is a program answering membership queries for an unspecified
finite algebra. An explicit joint recognizing table, including the
letter images, would give the transducer of Section~\ref{sec:problem}
and the reachability test of Section~\ref{sec:groups} immediately.
In the second construction one infinite algebra and its two-letter
alphabet stay fixed throughout.

\begin{proposition}\label{prop:nonuniform}
There is no uniform procedure for first-level membership from a base
membership program alone, even with the promise that the group-language
algebra is finite on each input alphabet.
\end{proposition}
\begin{proof}
Given a machine, take the trivial basis if it never halts. Otherwise
take all languages recognized by elementary abelian $p$-groups for the
first prime $p$ greater than both $2$ and the halting time. The algebra
is finite on each alphabet, by the Parikh map modulo $p$. To test
membership of a nonconstant regular language with syntactic monoid of
size $m$, simulate the machine through time $m$. A later prime exceeds
$m$, so the nontrivial syntactic monoid could not be a quotient of a
$p$-group. If the machine has halted, test whether the syntactic monoid
is an abelian group of exponent dividing the prescribed $p$. Constants
are always admitted.

On $\{a,b\}$ the language $(ab)^*$ belongs to $B_1$ in the halting
case. Track $\#a-\#b$ modulo $p$, forbid $a$ outside prefix residue
zero and $b$ outside prefix residue one, and require final residue zero.
For the trivial basis $(ab)^k$ and $(ab)^k a$ agree on all scattered
subwords of length at most $k$ but differ in membership. No first-level
expression distinguishes them for all $k$. The putative procedure
would decide halting.
\end{proof}

\begin{proposition}\label{prop:fixed}
On $A=\{a,b\}$ there is a single quotient-closed Boolean algebra of
group languages with decidable membership and undecidable $B_1$ membership.
\end{proposition}
\begin{proof}
Number machines $0,1,\ldots$ and dovetail their runs. At stage $s$
choose a positive integer $k_s$ larger than all previous ones with
$k_s\not\equiv k_i\pmod{p_i}$ for every prime already assigned.
This is effective by the Chinese remainder theorem. Process every new
halting discovery $i\le s$ among machines observed through $s$ steps,
assigning it a fresh prime $p_i>\max(s,k_s,2)$ and the morphism
\[
 \eta_i(a)=1,\qquad \eta_i(b)=-k_i\quad\text{in }\mathbb Z/p_i\mathbb Z.
\]
Use each prime only once. Take $\G$ to consist of languages recognized
by finite products of the issued maps. This is a quotient-closed
Boolean algebra of group languages.

Given a regular language with syntactic monoid of size $m$, simulate
through stage $m$ and test recognition by the product issued so far.
Indeed the image of each finite subfamily is the full product since
$a$ generates it by coprimality. A quotient of size at most $m$ kills
every factor of prime order greater than $m$, so later maps cannot
affect the test.

The language $L_e=(a^{k_e}b)^*$ is computable from $e$. If machine
$e$ halts then $\eta_e$ tracks positions $0,\ldots,k_e$ injectively.
Forbid $a$ except at prefix residues $0,\ldots,k_e-1$ and $b$ except at
$k_e$, and require final residue zero. This defines $L_e$ in $B_1(\G)$.

If machine $e$ never halts then $k_e-k_i$ is nonzero modulo every
issued prime. For primes issued before the choice of $k_e$ this is the
avoidance rule. For those issued later, including at stage $e$, the
absolute difference is positive and smaller than the new prime.
Thus $u=a^{k_e}b$ generates the entire image of every finite product
$\eta$ of issued maps. Let $d$ be its group order. In $u^d$ both
letters occur at every group prefix value, since consecutive copies
start at all values. For any marker bound $k$ the two words
\[
 u^{(k+1)d}\qquad\text{and}\qquad u^{(k+1)d}a^d
\]
have the same total image and the same annotated scattered subwords
through length $k$, in the notation of Proposition~\ref{prop:loop}.
Only the first belongs to $L_e$. Every finite expression uses some
such joint product and marker bound, so $L_e\in B_1(\G)$ exactly when
machine $e$ halts.
\end{proof}

Proposition~\ref{prop:fixed} uses selected cyclic coordinates on
$\{a,b\}$ only. It yields no conclusion by itself about a language
variety closed under arbitrary changes of alphabet. Allowing all
assignments into all finite abelian groups gives the decidable basis
of Section~\ref{sec:groups}.

\section{Finite checks and their scope}\label{sec:tests}

The accompanying program \texttt{verify.py} implements both searches
for Theorem~\ref{thm:main}. Its neutral-test callback takes a finite
automaton with possible empty transitions, equivalent by determinization
to the DFA interface. Built-in tests cover a finite permutation
action, length congruences, all finite groups, finite $p$-groups
and finite abelian groups.
The searches are exhaustive and can be impractical even on small
inputs. The documentation gives input conventions and a unary example.

An optional certificate must use immutable, reusable data. States,
rows and each row's list of rules must be tuples. The checker reads
the rules once to build traces and again to verify the neutral
obligations of every declared rule. It rejects one-shot iterators
before either pass. A rejected proposal leaves the ordinary search
in force.

\paragraph{Traces and synchronized inclusion.}
The program stores grades in increasing index order and reverses them
for vector comparison. Each occurrence of a promotion tag gets a fresh
automaton copy. After trimming, it computes the neutral rows and uses
their stripped roots as starts for $U$. To test \eqref{eq:letter} it
copies the source grammar with labels replaced by $\mu(a)$, since all
required shapes and grades come from the source.

For synchronized inclusion it computes the greatest simulation between
a source state and tuples of target states with matching grades and
multiplied label. Every allowed source child must have a matching tuple
of allowed children. Survival implies inclusion by induction on finite
trees. Conversely a deleted pair has a finite failing tree. A mismatch
of label or grades fails on a leaf. Otherwise one source child defeats
each possible response by a tree from an earlier deletion step.
Combine their child lists at the common source child root. This is
allowed, and adding children preserves all the failures. The same
argument handles alternatives at the start. This proves exactness for
the grammar format used here.

\paragraph{Transfer and joins.}
For each input tree at a source state, store its grade maxima and the
\emph{set} of possible output states together with their maxima and
highest changed index for that same tree. Append child forests in
descending edge index. After including index $k$ above the incoming
index, the accumulated tree is the local $k$-request, so apply the
two clauses of $\preceq_k$. At the incoming index take least closure
under appending already computed summaries. Induction on tree size
and on formation of summaries gives both directions of the test.
For two fixed input root states it suffices to find one neutral output
row and one state at the retained root covering all their child options.
Otherwise combine a failing child for each candidate pair into the two
input forests. Moved branches transfer independently, so this would
contradict the universal join condition.

\paragraph{Group computations.}
For all groups and for $p$-groups the program implements
Lemma~\ref{lem:scc} by adding inverse edges within components. For an
edge of value $g$ with return of value $h$, the path of value
$h(gh)^{d-1}$ simulates $g^{-1}$ when $(gh)^d=1$. In the free group
the resulting component has the subgroup generated by the signed
loops in the lemma, by telescoping. For $p$-groups the program folds
at one component vertex and adds generators of every quotient graph
passing the density test of Section~\ref{sub:density}. These generate
exactly the closure. Changing the entry conjugates the loop subgroup.
The accepting paths now give the closed products of
\eqref{eq:closedprod}, tested by free cancellation.

For abelian groups choose a base vertex in each component and record
the vector $v_x$ of letter counts on one path from the base to $x$.
An internal edge $x\xrightarrow{a}y$ contributes the lattice generator
$v_x+e_a-v_y$, with $e_\eps=0$. A traversal from $o$ to $z$ contributes
the offset $v_z-v_o$, to which we add the intervening edge vectors.
Indeed changing the base to the entry vertex changes each path vector
by the same translation modulo the lattice. The program keeps a
separate coset for each itinerary and solves its integer membership
test by Euclidean row operations. For the other search, reduction of
the count vector modulo a common $d$ suffices, since every finite
abelian assignment factors through such a map.

\paragraph{Finite tests for nonpointlikeness.}
On a fixed coordinate record just the group value at depth zero.
At depth $j$ record all tuples of at most $r$ marked letters with
the depth-$(j-1)$ signatures of the gaps. Appending a letter either
extends the final gap or creates a new marker and empty final gap.
These are finite deterministic signatures. Their cells belong to
$B_j$ by induction, since occurrence of each tuple is a marked product
of lower cells. Every finite list of tests is constant on some such
cells, by taking a joint coordinate and the maximum arity throughout
its expressions. Reachability in product with $M$ tests for a common
cell. Diagonal enumeration of coordinates and arities, interleaved
with certificate checks, is fair.

\paragraph{Examples and limits of verification.}
For Example~\ref{ex:neutral} over the $3$-group basis, the program
checks explicit certificates placing the odd and positive even labels
in one class through level six. For $\mathrm{MOD}$ the
parity coordinate separates them already at the basis.
The tests check that an iterator in a proposed certificate is rejected
and leaves the modular membership answer unchanged. Four separate
rejection tests exercise neutrality of the old row, splitting of old
branches, the sandwich inclusion and idempotence of the old label.

The suite compares the full-group kernel with weak conjugation
\cite{Ash} on 51 transition systems and tests 528 combinations of
connected two-vertex inverse graphs with independent binary group
assignments to signed letters. On all two-state two-letter transition
relations with distinct fixed endpoints, it compares the lattice
answer with direct reachability modulo twelve. This comparison concerns
only these finite instances. The suite also tests finite prefixes of
Proposition~\ref{prop:fixed}, deletion of predecessor permissions,
a necessary grade transfer, small certificate enumeration, nested
grid products and restrictions, and signatures against literal marked
positions. The compactness, well-quasi-order, enlargement and termination
arguments are mathematical proofs. The finite checks neither certify
these arguments nor decide the unrestricted solvable kernel.

\section*{Formalization}
\pdfbookmark[1]{Formalization}{formal}
The Lean~4 companion proves the 22 numbered theorems, propositions,
lemmas and corollaries. For Theorem~\ref{thm:main} it proves termination
and correctness relative to a neutral test correct on every DFA over
the given alphabet. The formal level is indexed by $n+1$ for
$n\in\mathbb N$ starting at zero. The algorithm augments its joint
action with the set of letters read. The companion supplies the five tests of
Corollary~\ref{cor:bases} and the eight transformations in
Theorem~\ref{thm:sol}. The latter supply no unconditional algorithm for
all solvable groups. No running-time estimate is formalized.

The formal cover search enumerates expressions directly. Its other
search can guess a subset of the neutral rows and check each one.
The formal decomposition in Lemma~\ref{lem:scc} uses state elimination, and the
abelian procedure searches for a lattice witness or a separating
cyclic quotient. The formal proofs in Section~\ref{sec:weak} use
program codes and pairwise coprime moduli. The sharper stage count
in the proof of Lemma~\ref{lem:enlarge}, the consequences in
Sections~\ref{sub:finitefactor}, \ref{sub:binary} and~\ref{sub:nil},
Examples~\ref{ex:neutral} and~\ref{ex:a5}, and the Python implementation
and experiments of Section~\ref{sec:tests} are outside this scope.

\section*{Author contributions and use of AI}
\pdfbookmark[1]{Author contributions and use of AI}{contributions}
Qian Peng and Peiwei Wu conceived the research program, shaped the framework and proof strategy, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript drafting.

\end{document}